\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{enumitem,booktabs,array}
\usepackage[margin=1.1in]{geometry}
\usepackage[svgnames]{xcolor}
\usepackage{hyperref}
\usepackage{orcidlink}
\hypersetup{colorlinks=true,allcolors=Navy,breaklinks=true,
 pdftitle={Bessel periods and the non-tempered Gan\textendash Gross\textendash Prasad conjecture for real unitary groups},
 pdfauthor={Xiang Fan},
 pdfsubject={Bessel periods on L-packets of Arthur type in odd codimension},
 pdfkeywords={Gan-Gross-Prasad conjecture, real unitary groups, Bessel models, Arthur parameters, branching laws}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{bracketleftbigg}{005B}
  \pdfglyphtounicode{bracketrightbigg}{005D}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{braceleftBigg}{007B}
  \pdfglyphtounicode{bracerightBigg}{007D}
  \pdfglyphtounicode{parenlefttp}{239B}
  \pdfglyphtounicode{parenleftbt}{239D}
  \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{braceex}{23AA}
  \pdfglyphtounicode{circleplusdisplay}{2A01}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{integraltext}{222B}
  \pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{hatwide}{02C6}
  \pdfglyphtounicode{tildewide}{02DC}
  \pdfglyphtounicode{mapsto}{007C}
\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\setlist[enumerate]{label=\textup{(\roman*)},ref=\roman*,leftmargin=2.1em}
\setlist[itemize]{leftmargin=1.8em}
\title[Bessel periods for real unitary groups]{Bessel periods and the non-tempered\\
Gan--Gross--Prasad conjecture for real unitary groups}
\author[Xiang Fan]{Xiang Fan\,{\protect\normalsize\orcidlink{0000-0003-2141-6657}}}
\address{School of Mathematics, Sun Yat-sen University, Guangzhou 510275, China}
\email{\href{mailto:fanx8@mail.sysu.edu.cn}{fanx8@mail.sysu.edu.cn}}
\date{}

\begin{document}
\raggedbottom
\begin{abstract}
We classify all pairs of $L$-packets of Arthur type admitting a Bessel
period for real unitary groups in odd codimension. Our criterion replaces
relevance in the non-tempered Gan--Gross--Prasad conjecture. Whenever
a period exists, the multiplicities sum to one over the relevant pure
inner forms and the predicted root numbers identify the distinguished pair.

In the tensor product model, relevance of the first parameter and the
dual of the second suffices. Only blocks of length three and good parity
require a change in the matching rule. Such a block can match two
singletons at neighboring weights. At singular infinitesimal character,
two such blocks can supply each other with a missing weight. We determine
which matches can occur simultaneously.

We construct counterexamples to the necessity of relevance in every
positive odd codimension and in arbitrarily large rank. One can take
both groups quasi-split and both representations infinite-dimensional
and non-tempered with regular infinitesimal characters.

The proof uses a relative Capelli identity and the geometry of orthogonal
orbits on partial flags to decide when a period on standard modules
descends to their Langlands quotients.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:introduction}

Gan, Gross and Prasad \cite[pp.~2304--2306, 2320--2321]{GGP20} ask which
pairs of $L$-packets of Arthur type admit a Bessel period. For real unitary
groups, we give a complete classification. Our matching rule accounts for all
exceptions to the necessity of relevance, including those with singular infinitesimal characters and repeated Arthur blocks.

The trivial representation of $\mathrm U(1,2)$ restricts to the trivial
representation of its compact subgroup $\mathrm U(0,2)$. Multiplication
of scalars gives a nonzero invariant bilinear form. For the parameters in
\eqref{eq:first}, the non-tempered Gan--Gross--Prasad conjecture predicts
that every such form vanishes \cite[Conjecture~6.1(a), p.~2321]{GGP20}.

Let $A,B$ be Arthur parameters with $\dim A-\dim B$ positive and odd.
Write $d(A,B)$ for the sum of Bessel multiplicities in their associated
$L$-packets over the relevant pure inner forms.
A pair $(\pi,\sigma)$ is \emph{distinguished} if it admits
a \emph{Bessel period}, a nonzero continuous linear functional
transforming under the Bessel subgroup by its prescribed character
\cite[\S12, pp.~43--45]{GGP}.

The matching rule in Section~\ref{subsec:matching} determines
whether $d(A,B)$ is zero or one. With relevance tested on
$(A,B^\vee)$, Theorem~\ref{thm:main} proves the multiplicity-one
and root-number predictions in parts~(b) and~(c) of
Conjecture~6.1 \cite[pp.~2306, 2321]{GGP20} and extends them
to every exception to part~(a).

Corollary~\ref{cor:regular} gives counterexamples to part~(a) in
every positive odd codimension and in arbitrarily large rank.
Both groups are quasi-split, both representations are
infinite-dimensional and non-tempered, and both infinitesimal
characters are regular.

\subsection{The matching rule}\label{subsec:matching}
Put $\nu(z):=z\bar z$ for $z\in\mathbb C^\times$. For
$x\in\frac12\mathbb Z+i\mathbb R$ and a positive integer $j$, write
\[
 \chi_x(z):=(z/\lvert z\rvert)^{2\operatorname{Re}x}\nu(z)^{i\operatorname{Im}x},
 \qquad
 [x,j]:=\chi_x\boxtimes\operatorname{Sym}^{j-1}(\mathbb C^2).
\]
The block $[x,j]$ has \emph{center} $x$ and \emph{length} $j$.
Evaluating the Arthur $\mathrm{SL}_2(\mathbb C)$ factor at
$\operatorname{diag}(\nu^{1/2},\nu^{-1/2})$ gives the
\emph{associated Langlands parameter}
\begin{equation}\label{eq:associated}
   \phi_{[x,j]}=\bigoplus_{a=0}^{j-1}
                           \chi_x\nu^{(j-1)/2-a}.
\end{equation}
We extend \eqref{eq:associated} additively to sums of blocks.
The Harish-Chandra coordinates of $[x,j]$ decrease from $x+(j-1)/2$
to $x-(j-1)/2$ in steps of one.

In dimension $n$, a block $[x,j]$ has \emph{good parity} if
$x\in (n-j)/2+\mathbb Z$. An \emph{Arthur parameter} is a sum of
blocks of total length $n$ in which blocks of bad parity occur in pairs
$[x,j]+[\bar x,j]$. This is the conjugate self-duality condition
of sign $(-1)^{n-1}$ in the description of parameters by base change
\cite[\S5.1]{Ichino}. In particular a block of bad parity with real
center occurs an even number of times. A block of length one will
be called a \emph{singleton}.

Conjecture~6.1 tests the given parameters for relevance and defines
the period on $\pi\widehat\otimes\sigma$. In codimension one an invariant
bilinear form compares $\pi$ with $\sigma^\vee$. For instance,
on a nontrivial smaller group two determinant characters give
a period precisely when their powers are opposite.
Following Chen, Chong and Wang \cite[Conjecture~1.1(1)]{CCW},
we use the restriction convention and test relevance on
\[
                         X:=A,\qquad Y:=B^\vee .
\]
Since $\chi_x^\vee=\chi_{-x}$, duality negates the centers.
Ordinary \emph{relevance} \cite[p.~2306]{GGP20} requires a partition
into pairs $[x,j]\longleftrightarrow[x,j-1]$ ($j\geqslant2$) in
either order and unused singletons.

Return to the trivial representations on spaces $V,W$ of signatures
$(1,2),(0,2)$ with positive orthogonal complement. These give a
relevant pure inner form of the quasi-split pair of signatures
$(2,1),(1,1)$. Take
\begin{equation}\label{eq:first}
        A=[0,3],\qquad B=[1/2,1]+[-1/2,1].
\end{equation}
Both associated packets contain the trivial representation on the
indicated group. Indeed, the half modulus of the stabilizer of an
isotropic line in $\mathrm U(1,2)$ is $\nu$. Integration of densities
on the space of such lines exhibits the trivial representation as the
Langlands quotient with parameter $\nu+1+\nu^{-1}$. On the compact
group $\mathrm U(0,2)$ the trivial representation has Harish-Chandra
parameter $(1/2,-1/2)$, hence Langlands parameter
$\chi_{1/2}+\chi_{-1/2}$ by Ichino's description of discrete series
packets \cite[\S5.3.1]{Ichino}.

The block $[0,3]$ would need a partner of length two. Both parameters
are self-dual, so neither convention gives relevance. Chen, Chong
and Wang give a parallel example over a nonarchimedean field
\cite[p.~4, after Remark~1.3]{CCW}.

We say that \emph{condition~\textup{(C)}} holds, and write
$\mathcal C(X,Y)$, if the blocks can be partitioned into ordinary
pairs, unused singletons and groups of the following two kinds.
\begin{align}
 [x,3]&\quad\longleftrightarrow\quad
                  [x-1/2,1]+[x+1/2,1],\label{eq:split}\\
 [x,3]+[x+\epsilon,1]&\quad\longleftrightarrow\quad
                  [x+\epsilon/2,3]+[x-\epsilon/2,1],
                  \qquad \epsilon\in\{1,-1\}.\label{eq:mutual}
\end{align}
Both groupings are allowed in either order and use only blocks of
good parity. At each center $x$ on each side, at most one copy of
$[x,3]$ may enter \eqref{eq:split} or \eqref{eq:mutual}, and only if
that side contains no $[x,1]$. Each occurrence of a block may be
used only once.

\begin{theorem}\label{thm:main}
Let $A$ and $B$ be Arthur parameters for real unitary groups with
$\dim A-\dim B$ positive and odd. The sum $d(A,B)$ is one if
$\mathcal C(A,B^\vee)$ holds and zero otherwise. In the former case the distinguished
pair is unique, and its component-group characters are given by
the Gan--Gross--Prasad root-number formula.
\end{theorem}

For the root-number conventions, see the proof of Proposition~\ref{prop:unique}.

The theorem concerns the associated $L$-packets for the two given
parameters, allowing repeated blocks, both parities and singular
infinitesimal characters.

\subsection{Regular and singular parameters}
If neither parameter contains a good-parity block of length three,
ordinary relevance is necessary and sufficient. When both
infinitesimal characters are regular, \eqref{eq:split} is the only
new possibility. Indeed, the singleton on the left of
\eqref{eq:mutual} repeats an endpoint of the length-three block.
The next result shows that \eqref{eq:split} gives counterexamples
on quasi-split groups of unbounded rank.

\begin{corollary}\label{cor:regular}
Let $r\geqslant0$ and $k\geqslant1$ be integers. Put $m=2k+r+1$. On
$\mathrm U(m+2,m+1)\times\mathrm U(2k+2,2k+2)$ there is a distinguished
pair in the associated $L$-packets of two self-dual Arthur parameters
that fail relevance. Both representations are infinite-dimensional
and non-tempered, with regular infinitesimal characters.
\end{corollary}

The codimension is $2r+1$, independently of $k$.
The proof in Section~\ref{subsec:regular} constructs the parameters
and computes the two signatures from the root numbers.

The grouping \eqref{eq:mutual} is needed at singular infinitesimal
character. Take
\[
       X=[0,3]+[1,1]+[3,1],\qquad
       Y=[1/2,3]+[-1/2,1].
\]
Neither side contains a block of length two, and $Y$ has only one
singleton. Thus \eqref{eq:split} cannot account for the block $[0,3]$.
The two length-three blocks can instead be grouped together by
\eqref{eq:mutual}, leaving $[3,1]$ unused.

The restriction on central singletons is essential, even at fixed
infinitesimal characters. Keep $B$ as in \eqref{eq:first} and compare
\[
 A'=[0,3]+2[0,1],\qquad
 A''=[1,1]+3[0,1]+[-1,1].
\]
Adding the two central singletons to $[0,3]$ rules out
\eqref{eq:split}, so $d(A',B)=0$. The parameter $A''$ has the
same Harish-Chandra coordinates as $A'$. Now every block on
both sides is a singleton, so Beuzart-Plessis's tempered
theorem \cite[Theorem~12.4.1]{BP} gives $d(A'',B)=1$.

\subsection{The Bessel model and the sum over inner forms}
Let $\Pi_{\phi_A}$ denote the \emph{Vogan $L$-packet} attached to
$\phi_A$ by \eqref{eq:associated}. It is the disjoint union of the
packets over the complex Hermitian spaces of dimension $\dim A$
\cite[\S5.1]{Ichino}. Write $\dim B=n$ and $\dim A=n+2r+1$,
with $r\geqslant0$. Fix a Hermitian space $Z$ with basis
$z_{-r},\ldots,z_r$ and form $h(z_i,z_j)=(-1)^n\delta_{i,-j}$.
The relevant pairs are $(V,W)$ with $V=W\perp Z$, as $W$ runs
over the isometry classes in dimension $n$.

Following Xue \cite[\S2.2]{Xue} and Chen, Li and Ren
\cite[(2.1)--(2.7)]{CLR}, let $N$ be the unipotent radical
of the parabolic in $\mathrm U(V)$ stabilizing the flag
\[
  \langle z_r\rangle\subset\langle z_r,z_{r-1}\rangle
            \subset\cdots\subset\langle z_r,\ldots,z_1\rangle.
\]
On $H:=\Delta\mathrm U(W)\ltimes N$ take the character trivial on
$\Delta\mathrm U(W)$ given on $N$ by
\[
  \xi(u):=\psi_{\mathbb R}\left(\operatorname{Tr}_{\mathbb C/\mathbb R}
                  \sum_{i=0}^{r-1} h(z_{-i-1},uz_i)\right),
       \qquad \psi_{\mathbb R}(t):=e^{-2\pi it}.
\]
For $r=0$ the flag is empty and $N=1$.
We allow $W=0$, with the empty parameter for the trivial group.
In the Casselman--Wallach category \cite[Definition~2.2.14]{Chen},
with continuous homomorphisms, put
\[
  m(\pi,\sigma):=\dim\operatorname{Hom}_{H}
          \bigl(\pi\widehat\otimes\sigma,\xi\bigr),\qquad
  d(A,B):=\sum_{(\pi,\sigma)\in
   (\Pi_{\phi_A}\times\Pi_{\phi_B})_{\rm rel}}m(\pi,\sigma),
\]
where the subscript restricts the sum to the relevant pairs of spaces.
Thus a Bessel period is a nonzero element of this Hom space.
Theorem~\ref{thm:main} treats the Bessel case of Conjecture~6.1.
It makes no assertion about Fourier--Jacobi models.

\subsection{Relation to earlier work}
Gan, Gross and Prasad formulated the root-number criterion in
their local conjecture \cite[\S6 and Conjecture~17.3]{GGP}.
For tempered representations of real unitary groups, Beuzart-Plessis
proved existence and uniqueness across pure inner forms
\cite[Theorem~1]{BP}, and Xue proved the root-number criterion
\cite[Theorem~2.2]{Xue}.
Chen, Li and Ren give a trace formula proof
\cite[Theorem~1.1]{CLR}. Xue also proved the character criterion
for generic $L$-packets, those containing a representation with a
Whittaker model \cite[Theorem~1.1]{XueGen}. The standard modules
in that case are irreducible \cite[\S1.1]{XueGen}. In
\eqref{eq:first} the standard module for the larger group is reducible.

In codimension one, Kobayashi and Speh use translation to prove
nonvanishing for families of cohomologically induced representations
satisfying interlacing conditions \cite[Theorem~8.6 and \S9.5.3]{KS}.
For our packets, Chen's multiplicity formula
\cite[Conjecture~3(1) and Theorem~A]{Chen} and the tempered theorem
single out one pair of standard modules with a unique line of periods
(Proposition~\ref{prop:unique}). Condition~\textup{(C)} decides
whether the period factors through both Langlands quotients.

For successive general linear groups over
$\mathbb R$ or $\mathbb C$, Cheng Chen and Rui Chen proved
that a period for representations of Arthur type forces ordinary
relevance \cite[Theorem~1.1]{CC}, as predicted in Conjecture~5.1 of
Gan, Gross and Prasad \cite[p.~2312]{GGP20}. For nonarchimedean unitary and
orthogonal groups, Chen, Chong and Wang prove sufficiency in the
Bessel case and necessity under a triviality hypothesis on the
Deligne factor, subject to the packet hypotheses they specify
\cite[Theorem~1.2 and Remark~1.3]{CCW}. Their Conjecture~9.4
\cite[p.~57]{CCW} asks whether necessity holds on split forms over
nonarchimedean fields. In the real unitary case even quasi-split
groups admit the counterexamples of Corollary~\ref{cor:regular}.

For quasi-split $\mathrm U_2\subset\mathrm U_3$ over a nonarchimedean
field, the trivial representation of $\mathrm U_2$ has parameter
$[2]$ in the notation of Gan, Gross and Prasad \cite[Theorem~11.6]{GGP20}.
For the compact group in \eqref{eq:first} it has two singletons.

The associated $L$-packet lies in the full Arthur packet
\cite[Theorem~22.7(a)]{ABV} (Lemma~\ref{lem:bad}).
Gan, Gross and Prasad include archimedean fields, where the
Weil--Deligne group is the Weil group \cite[\S2, p.~2304]{GGP20}.
If the condition on the Deligne $\mathrm{SL}_2$ in Conjecture~7.1(i)
\cite[p.~2322]{GGP20} is read as vacuous over $\mathbb R$,
then \eqref{eq:first} also disproves the necessity of relevance
for full Arthur packets. Part~(ii) allows different parameters for
the same distinguished pair. Our results leave this question open.

\subsection{Outline of the proof}
Why does relevance change only at length three?
Proposition~\ref{prop:test} gives an inequality for each length.
A block of length at least four has two consecutive positive
exponents. The corresponding characters of $\mathbb C^\times$
induce a representation of $\mathrm{GL}_2(\mathbb C)$ with a
determinant quotient. Restriction from an isotropic plane forces
the inequality (Section~\ref{sec:remove}).

A block of length three has only one positive exponent. To
distinguish it from three singletons we translate one coordinate
at a time. A relative Capelli identity detects the translated
period through a pole of a resolvent (Section~\ref{sec:translation}).
On a partial flag the rank of a composite detects blocks spanning
two steps (Section~\ref{sec:orbits}). If all $n$ exchanges join
the same two adjacent levels, at most $n+1$ coordinates at the
upper level remain after all possible translations to the lower
one. A slice of symmetric matrices gives this bound
(Section~\ref{sec:slices}). It allows at most one exceptional
block per center. Section~\ref{sec:necessity} counts the singletons
these blocks require at each weight and proves necessity.

For sufficiency we descend the same period through each quotient
map separately (Section~\ref{sec:quotient}). When length-two
blocks exhaust the singletons at a weight, stalks on these slices
give signs that exclude a period on the kernel. This settles ordinary
relevance. For \eqref{eq:split} and \eqref{eq:mutual} we transfer
the period between consecutive members of a translation string
(Section~\ref{sec:restore}). The induction proving
Theorem~\ref{thm:main} is in Section~\ref{subsec:proof}.

\section{Matching inequalities and the distinguished pair}\label{sec:periods}

We first express \textup{(C)} in terms of block multiplicities.
We then use the tempered theorem to identify the only pair
that can admit a period.

\subsection{A numerical criterion for the matching}\label{subsec:inequalities}
For a parameter $X$ let $b_X(x,j)$ be the multiplicity of $[x,j]$.
For $j\geqslant1$ put
\[
 X_j(x):=\sum_{i\geqslant0}b_X(x,j+2i),\qquad
 e_X(x):=\max\{0,X_3(x)-Y_2(x)\},
\]
and use the same notation with $X$ and $Y$ exchanged. Thus $X_j(x)$
counts the blocks of center $x$ that contribute the exponent $(j-1)/2$
in \eqref{eq:associated}. In particular the associated parameter
determines the original blocks, since $b_X(x,j)=X_j(x)-X_{j+2}(x)$.
We call $e_X(x)$ the \emph{defect} at $x$.
It depends on both parameters. For ordinary relevance one needs
$X_j(x)\leqslant Y_{j-1}(x)$ for all $j\geqslant2$ in both orders.
The next proposition shows exactly how one missing partner at
$j=3$ changes the requirements at $j=2$.

\begin{proposition}\label{prop:test}
Condition $\mathcal C(X,Y)$ holds if and only if the following
inequalities and restrictions hold for every $x$, in both orders.
\begin{enumerate}
\item $X_j(x)\leqslant Y_{j-1}(x)$ for $j\geqslant4$.
\item $e_X(x)\leqslant1$. Equality requires $[x,3]$ to have good
parity and $X_1(x)=X_3(x)$.
\item The following bound holds at each center.
\begin{equation}\label{eq:capacity}
       X_2(x)+e_X(x-1/2)+e_X(x+1/2)\leqslant Y_1(x).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
First consider ordinary relevance. At a fixed center the numbers of
blocks of length $j\geqslant2$ in $X$ paired with blocks of
lengths $j-1$ and $j+1$ in $Y$ must be
\[
                 X_j-Y_{j+1},\qquad Y_{j+1}-X_{j+2},
\]
respectively. Count downwards from the largest length. Once
the $Y_{j+1}-X_{j+2}$ longer partners are assigned, exactly
$b_X(x,j)-(Y_{j+1}-X_{j+2})=X_j-Y_{j+1}$ shorter partners are
needed. The number of unused singletons in $X$ is $X_1-Y_2$.
Thus the inequalities $X_j\leqslant Y_{j-1}$ for $j\geqslant2$ in both orders
are necessary and sufficient. For blocks of bad parity the matchings
can be made in conjugate pairs. The counts for $x$ and $\bar x$
agree, and when $x$ is real they are even.

Now suppose the three conditions hold. Wherever $e_X(x)=1$ there
is a block $[x,3]$, since $X_5(x)\leqslant Y_4(x)\leqslant Y_2(x)$.
Temporarily replace one such block by $[x,1]$. Do this on both sides.
Only $X_3$ and $Y_3$ can change. The ordinary inequalities
now hold, and $X_1-Y_2$ still counts the unused singletons in $X$.
At a replacement in $X$ we have $X_1=X_3=Y_2+1$ before the change.
Thus the new singleton is the only one there and is unused.

By \eqref{eq:capacity} we can assign to each replaced block an
unused singleton on the opposite side at each neighboring center,
using each singleton at most once. Neighboring replacements on opposite
sides must use each other's temporary singletons. Neither can have
a second such neighbor, since both neighbors would need its only singleton.
Restoring the two blocks gives \eqref{eq:mutual}. A replacement with
no such neighbor gives \eqref{eq:split}.

Conversely, start with a grouping and make the temporary replacements
at all exceptional blocks. This leaves an ordinary matching with the
temporary singletons and the singletons used in the exceptional groups
all free. At a replacement the temporary singleton is the only one
of that center on its side. Hence $X_1-Y_2=1$ there, and before
replacement $X_3=X_1$. Elsewhere there is no defect. Counting the
free singletons required by the neighboring replacements gives
\eqref{eq:capacity}.
\end{proof}

\subsection{Tempered cores and standard modules}
Write $s(V):=p-q$ for the signature difference of a Hermitian space
of signature $(p,q)$. Our convention for the complementary line gives
\begin{equation}\label{eq:forms}
                 s(V)-s(W)=(-1)^{\dim W}.
\end{equation}
Removing hyperbolic planes preserves this relation. If the smaller
space becomes the larger one, the sign in \eqref{eq:forms} reverses
when we exchange the two spaces. In expressions such as
$m(\pi_0,\sigma_0)$ we keep the arguments in their original order
and form the Bessel subgroup using whichever space is larger.
Reordering the spaces changes the comparison parameters to
$(Y^\vee,X^\vee)$. All the matching conditions are invariant under
interchange and simultaneous duality. We always give centers in the
coordinates of $X,Y$. To pass from $Y$ to the inducing data for
$\sigma$, dualize the unitary character and keep the positive
real exponent. Thus a block $[y,j]$ in $Y$ contributes
$\chi_{-y}\nu^{(j-1)/2}$ to the inducing data for $\sigma$ if
$j\geqslant2$.

For $t\in\mathbb Z$ the angular character
$\rho_t(z):=(z/\lvert z\rvert)^t$ equals $\chi_{t/2}(z)$.
Complex conjugation of the argument gives
$\chi_x^c=\chi_{-\bar x}$, so the conjugate dual of $\chi_x$
is $\chi_{\bar x}$.

Use normalized induction, denoted by $\times$ on complex general
linear groups and by $\rtimes$ for induction to a unitary group.
The sum $T_A$ of the unitary characters in
$\phi_A$ is the \emph{tempered core} of $\phi_A$. Its multiplicity at $\chi_x$ is $X_1(x)$.
Write the characters of positive real exponent in $\phi_A$ as
$\chi_{x_i}\nu^{s_i}$, with $s_1\geqslant\cdots\geqslant s_a>0$.
Their conjugate duals are $\chi_{\bar x_i}\nu^{-s_i}$. For
$\pi_0\in\Pi_{T_A}$ put
\[
 M_A(\pi_0):=\chi_{x_1}\nu^{s_1}\times\cdots\times
            \chi_{x_a}\nu^{s_a}\rtimes\pi_0,\qquad
 J_A(\pi_0):=\operatorname{LQ}(M_A(\pi_0)),
\]
where $\operatorname{LQ}$ denotes the Langlands quotient. Characters
with the same real exponent form a twist of a unitary principal
series. To see that this principal series is irreducible, recall
that a complex general linear group viewed as a real group has
no real or imaginary roots. The Langlands
classification \cite[Theorem~6.1]{AVTV} gives a unique irreducible
quotient, and unitarity gives semisimplicity.

These quotients run over $\Pi_{\phi_A}$. The component group is the
one for $T_A$, with one generator for each distinct good-parity
character in $T_A$ \cite[\S2.1, (2.2)]{Xue}. The generator is
represented by a reflection
in its multiplicity space. The factors from nonzero exponents are
general linear groups, and those from bad-parity characters in $T_A$
are general linear or symplectic groups. All these factors are
connected. In the parametrization by characters the quotient retains
the label of $\pi_0$, as expressed by the commutative diagram
in Xue's description of the packet
\cite[\S1.1, diagram after (1.3)]{XueGen}.
We use Ichino's Whittaker datum
\cite[\S\S5.1--5.3]{Ichino} and the refined Langlands correspondence
of Adams and Afgoustidis \cite[Proposition~4.17 and Theorem~5.8]{AA}. We check the
identification of labels, including at repeated coordinates, in
Lemma~\ref{lem:labels} and the paragraph following its proof.

\subsection{The multiplicity bound and the root numbers}
Chen's multiplicity formula \cite[Conjecture~3(1) and Theorem~A]{Chen}
applies to the standard modules even when they are reducible. It gives
\begin{equation}\label{eq:standard}
       m(M_A(\pi_0),M_B(\sigma_0))=m(\pi_0,\sigma_0).
\end{equation}

\begin{proposition}\label{prop:unique}
For all $A,B$ we have $d(A,B)\leqslant1$. Only the quotients
formed from the unique distinguished pair of tempered cores can
contribute. Their component-group characters are the root-number
characters for $\phi_A,\phi_B$.
\end{proposition}

\begin{proof}
Each positive exponent requires one hyperbolic plane. By
\eqref{eq:forms}, removing these planes gives a bijection from
the relevant forms on which the two packets are nonempty to the
corresponding forms for the two cores. Pulling back along both
quotient maps injects the space of periods into the space on the
left of \eqref{eq:standard}. On the right, Xue's tempered criterion
\cite[Theorem~2.2]{Xue} gives the two character identities.
There is exactly one such pair across the relevant forms
\cite[Theorem~1.1]{CLR}.

For the root numbers we use the additive character
$\psi_{\mathbb C}(z):=e^{2\pi(\bar z-z)}$ and write
$\varepsilon(\phi):=\varepsilon(1/2,\phi,\psi_{\mathbb C})$.
In even dimension the Whittaker datum uses
$\overline{\psi_{\mathbb C}}$, whereas the root number uses
$\psi_{\mathbb C}$ itself \cite[pp.~996, 998, 1000]{Xue}.
Indeed, Ichino's character for $\mathfrak w_+$ is
$z\mapsto e^{2\pi i\operatorname{Im} z}$ \cite[\S5.2]{Ichino},
which differs from $\overline{\psi_{\mathbb C}}$ by a positive
real scaling of the argument.
For the generator indexed by $\chi_x$ in $T_A$, Xue's formula gives
$\varepsilon(\chi_x\otimes T_B)$. The remaining summands of
$\phi_B$ occur in conjugate-dual pairs. Tensoring with the conjugate
self-dual character $\chi_x$ preserves these pairs, each of which
contributes one by the identity of Gan, Gross and Prasad
\cite[Proposition~5.1(2)]{GGP} (see also Xue \cite[(2.4)]{Xue}).
Hence the value is $\varepsilon(\chi_x\otimes\phi_B)$. Similarly,
the generator indexed by $\chi_{-y}$ in $T_B$ has value
$\varepsilon(\phi_A\otimes\chi_{-y})$.
\end{proof}

We call these two quotients the \emph{specified quotients} and often
omit the arguments $\pi_0,\sigma_0$. Let $\eta_x$ be the prescribed
value at the generator indexed by $\chi_x$ in $T_A$. For two
adjacent good-parity characters of $T_A$ we obtain
\begin{equation}\label{eq:adjacent}
                 \eta_{x+1/2}\eta_{x-1/2}=(-1)^{Y_1(x)}.
\end{equation}
Indeed, after the paired terms cancel, a character $\chi_{-y}$ of
$T_B$ gives the two odd angular exponents $2x-2y\pm1$. The root
number for $\rho_j$ with $j$ odd is $-1$ for $j>0$ and $1$ for
$j<0$ in this convention \cite[(6.9)--(6.11)]{CLR}. Only $y=x$
gives opposite signs. The same product holds on the other side with
$X,Y$ exchanged. Adding two copies of a unitary character of good
parity on one side leaves all prescribed labels on the other side
unchanged. On the $Y$ side a prescribed label indexed by $y$
always means the label of $\chi_{-y}$ in $T_B$.

\subsection{Unitarity and induction for blocks of bad parity}
For $b\geqslant1$ put $D_b(\chi):=\chi\circ\det_b$ on
$\mathrm{GL}_b(\mathbb C)$.

\begin{lemma}\label{lem:bad}
Let $A_g$ be the sum of the good-parity blocks in $A$ and choose one
representative $[x_i,b_i]$ of each remaining pair, with multiplicity.
For corresponding core labels,
\begin{equation}\label{eq:bad}
              J_A\cong\left(\mathop{\times}_i D_{b_i}(\chi_{x_i})
                                \right)\rtimes J_{A_g}.
\end{equation}
Every $J_A$ is unitary.
\end{lemma}

\begin{proof}
The associated $L$-packet lies in the microlocal Arthur packet
by Adams, Barbasch and Vogan
\cite[Definition~22.6 and Theorem~22.7(a)]{ABV}. Indeed, each
intersection complex has nonzero microlocal multiplicity on its own
stratum. The same argument applies on pure inner forms
\cite[\S2.1, (2.5)]{DHXZ}.
The comparison of Arancibia Robert and
Mezo \cite[Theorem~11.1, pp.~1023--1024]{AM} identifies this
packet on each pure inner form with the packet of M\oe glin and
Renard, whose members are unitary. The induction theorem of
M\oe glin and Renard
\cite[Th\'eor\`eme~5.3(ii)]{MR}, applied to $A_g$,
gives the irreducibility of the right side of \eqref{eq:bad}.

To identify this representation, order Langlands parameters by
the norm of the real part of the continuous parameter. In the
expansion of a standard module its quotient has coefficient one
and every other term has strictly smaller norm
\cite[(15.1e) and the following paragraph]{AVTV}. The inverse
change of basis has the same property. With the trace form, adding
a general linear character of real exponent $s$ by induction to
a unitary group adds $2s^2$ to the squared norm.

Set $a_i=(b+1-2i)/2$. In the Grothendieck group of
$\mathrm{GL}_b(\mathbb C)$ the character formula gives
\begin{equation}\label{eq:weyl}
 [D_b(\chi)]=\sum_{w\in S_b}\operatorname{sgn}(w)
       \left[\mathop{\times}_{i=1}^b
          \bigl(z\mapsto\chi(z)z^{a_i}\bar z^{a_{w(i)}}\bigr)\right].
\end{equation}
Here $z^a\bar z^b$ means $(z/\lvert z\rvert)^{a-b}\nu(z)^{(a+b)/2}$,
which is single-valued since $a-b$ is integral.
On a regular diagonal element the alternating sum produces
the product of the two Weyl denominators and cancels the denominator
of the induced character. The regular semisimple characters determine
the class. Moreover
\[
 \sum_i\left(\frac{a_i+a_{w(i)}}2\right)^2
    =\sum_i a_i^2-\frac14\sum_i(a_i-a_{w(i)})^2 .
\]
Expand $J_{A_g}$ in standard modules and apply \eqref{eq:weyl} to
each determinant character. At the level of induced characters we
can reorder the inducing data and reflect negative exponents to
positive ones by conjugate duality. Induction at exponent zero gives
tempered constituents. By the displayed norm identity, only the
leading standard module for $J_{A_g}$ and the identity permutation
in each factor can give the maximal norm. For each odd $b_i$
this term contributes a unitary character of
bad parity at exponent zero. By Xue's tempered induction formula
\cite[Proposition~2.1(1)]{Xue}, inducing these characters into
the core preserves irreducibility and the core label. Thus $M_A$
is the unique standard module of maximal norm and has coefficient
one. Triangularity now identifies the irreducible induction with $J_A$.
\end{proof}

\subsection{Proof of Corollary~\ref{cor:regular}}\label{subsec:regular}
We keep the exceptional block and its two partners fixed.
Each increase of $k$ by one raises both dimensions by four and
preserves regularity. The root numbers will locate the period
on the two quasi-split groups.

Fix $r\geqslant0$ and put $m=2k+r+1$. For the construction alone
we also allow $k=0$. Choose integers $a_1,\ldots,a_m$ with
$a_1\geqslant4$ and $a_{i+1}-a_i\geqslant2$.
Take the self-dual parameters
\[
\begin{aligned}
 A&=[0,3]+\sum_{i=1}^m\bigl([a_i,1]+[-a_i,1]\bigr),\\
 B&=\sum_{t\in\{\pm1/2,\pm3/2\}}[t,1]
                 +\sum_{i=1}^k\bigl([a_i,2]+[-a_i,2]\bigr).
\end{aligned}
\]
All blocks have good parity. The following data will also locate
the period. The signs in $\pm a_i\pm1/2$ vary independently.
\begingroup
\small
\setlength{\arraycolsep}{4pt}
\[
\begin{array}{@{}lcc@{}}
\toprule
 & A & B\\
\midrule
 \text{Dimension} & 4k+2r+5 & 4k+4\\
 \text{Harish-Chandra coordinates}
    & 0,\ \pm1,\ \pm a_i\ (i\leqslant m)
    & \pm1/2,\ \pm3/2,\ \pm a_i\pm1/2\ (i\leqslant k)\\
 \text{Blocks of length $>1$} & [0,3] & [\pm a_i,2]\ (i\leqslant k)\\
 \text{Core signature} & (m+1,m)&(2,2)\\
 \text{Hyperbolic planes} & 1 & 2k\\
\bottomrule
\end{array}
\]
\endgroup
The dimensions differ by $2r+1$, and the gaps between the $a_i$
ensure regularity. Each $[\pm a_i,2]$ has a partner
$[\pm a_i,1]$, but $[0,3]$ has no partner $[0,2]$. Thus ordinary
relevance fails. Matching $[0,3]$ with the singletons at $\pm1/2$
as in \eqref{eq:split} gives a period by Theorem~\ref{thm:main}.

To verify the core signatures, count positive sums of a core weight
with the weights of the opposite core. For $A$ the counts are
$4,2,0$ according as the weight is positive, zero or negative.
The sign of each factor is negative exactly for a positive sum,
so all labels for $A$ are positive. For $B$ each weight has
positive sum with $a_1,\ldots,a_m$ and negative sum with their
negatives. The zero weight of the first core adds one positive
sum for each positive weight of $B$. The counts in decreasing
order are therefore $m+1,m+1,m,m$. The first two labels agree,
as do the last two. By Lemma~\ref{lem:labels} the core
signatures are $(m+1,m)$ and $(2,2)$. Adding one and $2k$
hyperbolic planes, respectively, places the period on
\[
             \mathrm U(m+2,m+1)\times\mathrm U(2k+2,2k+2).
\]

For $k\geqslant1$ the blocks of lengths three and two contribute
positive exponents $1$ and $1/2$, respectively. Thus both
representations are non-tempered. They are unitary by
Lemma~\ref{lem:bad}. A finite-dimensional irreducible unitary
representation of either group would be a determinant character,
since its noncompact simple derived Lie algebra cannot embed in
a compact Lie algebra. The Harish-Chandra coordinates of such a
character are consecutive. Both lists above have gaps, so both
representations are infinite-dimensional. Increasing $k$ preserves
the codimension $2r+1$.
\hfill$\square$

At $k=r=0$ the construction gives a period on
$\mathrm U(3,2)\times\mathrm U(2,2)$. The gap argument still applies to the
first representation. The second is a discrete series of
$\mathrm U(2,2)$.

\section{Restriction and the reduction to length three}\label{sec:remove}

To prove the inequalities of Proposition~\ref{prop:test} at
lengths at least four, we first reduce to consecutive dimensions.
Restriction from an isotropic line allows us to shorten a longest
block. Restriction from an isotropic plane forces a particular
character to occur on the opposite side. Each application removes
one copy and leaves a nonzero period.

\subsection{Induction and changes of dimension}\label{subsec:enlarge}
Let $\pi,\sigma$ be irreducible and let $\tau,\tau'$ be generic
representations of general linear groups, that is, irreducible
representations admitting a Whittaker functional. Chen's second inequality
\cite[Theorem~4.4.1]{Chen} gives
\begin{equation}\label{eq:lift}
       m(\tau\rtimes\pi,\tau'\rtimes\sigma)\geqslant m(\pi,\sigma).
\end{equation}
Either side may be left unchanged. We use \eqref{eq:lift} only for
characters of $\mathbb C^\times$ and twists of unitary principal
series of $\mathrm{GL}_2(\mathbb C)$. To check genericity in the
second case, realize the unipotent action on the open cell
$\mathbb C$ by translations $f(z)\mapsto f(z+u)$. For a
nontrivial unitary additive character $\psi$, choose a real direction
$v$ with $\partial_v\psi=c\psi$ and $c\ne0$. A Whittaker functional is
\[
           f\longmapsto c^{-1}\int_{\mathbb C}
                      \partial_v f(z)\,\psi(-z)\,dz .
\]
Indeed, the chart change $z\mapsto 1/z$ gives
$f(z)=O(\lvert z\rvert^{-2})$ and
$\partial_v f(z)=O(\lvert z\rvert^{-3})$ at infinity, with constants
controlled by first derivatives and values in the second chart.
The integral thus converges absolutely and defines a continuous
functional. Translation by $u$ multiplies it by $\psi(u)$, and
integration by parts on compactly supported sections proves
nonvanishing. A determinant twist is trivial on the unipotent group.

Changing dimensions requires us to reorder the inducing data.
For unitary $\chi,\eta$ and real $s,t$, we may interchange
$\chi\nu^s$ and $D_b(\eta\nu^t)$ if
\begin{equation}\label{eq:commute}
 \lvert s-t\rvert<(b+1)/2,\quad\text{or}\quad
 \lvert s-t\rvert=(b+1)/2\ \text{ and }\ \chi\ne\eta.
\end{equation}
We may also interchange them if their centers have distinct
imaginary parts. Twisting by $D_{b+1}(\eta^{-1}\nu^{-t})$
reduces the factors to $\xi=(\chi\eta^{-1})\nu^{s-t}$ and the
trivial representation of $\mathrm{GL}_b(\mathbb C)$.
The derivative used by Gourevitch \cite[Proposition~2.9]{Gou} is exact and
nonzero on every infinite-dimensional constituent. Here it has
dimension one, so at most one constituent is infinite-dimensional.
Reducibility would force a finite-dimensional submodule or quotient.
By Frobenius reciprocity \cite[Lemma~2.6]{Gou}, $\xi$ or $\xi^{-1}$
would then have the form
\[
                       \nu^{(b+1)/2}z^p\bar z^q,\qquad p,q\geqslant0
\]
with $p,q$ integers. These are the gaps between the first two coordinates
of the highest weights for the two complex Lie algebra factors.
The half modulus contributes
$(b+1)/2$. Thus the imaginary parts agree and
$\lvert s-t\rvert=(b+1+p+q)/2$, with $\chi=\eta$ if $p=q=0$.
Both orders are therefore irreducible, since inverse transpose
and basis reversal exchange the factors and invert $\xi$.
The nonzero intertwiner \cite[Proposition~2.3]{Gou} is an isomorphism.

\begin{lemma}\label{lem:enlarge}
For finite-length Casselman--Wallach representations $\pi,\sigma$
in a Bessel pair, add any prescribed numbers of hyperbolic planes
to the two spaces. Let $\gamma,\gamma'$ be the corresponding products
of independent spherical characters $\nu^{it}$, one per plane.
For almost all real values of the parameters,
\begin{equation}\label{eq:enlarge}
          m(\gamma\rtimes\pi,\gamma'\rtimes\sigma)=m(\pi,\sigma).
\end{equation}
\end{lemma}

\begin{proof}
When the dimension difference is $2r+1$, Chen's reduction to the
basic case \cite[pp.~7--9, Theorem~B(1) and \S4.2]{Chen} enlarges
the smaller space by $r+1$ planes, making it larger by one.
In the order of the Bessel model on p.~7 of that paper, the identity
is $m(\gamma'\rtimes\sigma,\pi)=m(\pi,\sigma)$ when $\sigma$ is
initially on the smaller group. The excluded parameters lie in a countable union of proper
polynomial zero sets. Each has measure zero on the purely imaginary
slice, since a complex polynomial vanishing on that slice is zero.

Starting with either the original or the prescribed dimensions,
we can reach the same sufficiently large pair of consecutive
dimensions. Indeed, once the dimensions are consecutive, each step
adds one plane to the smaller space and reverses their order.
Choose the final dimensions with their original parities. On each
side use the same list of characters in total along both paths,
including the prescribed characters on the second path. Induction
in stages and permutation of unitary characters identify the final
representations. Fubini's theorem now gives \eqref{eq:enlarge} for
almost all choices of the prescribed characters.

For the measurability used here, the compact models give a fixed
separable Fr\'echet space with continuously varying action. Choose
increasing defining seminorms $p_j$ on the completed tensor product
and a countable dense set. The condition $m\geqslant k$ is the union,
over $j,n$ and $k$-tuples from that set, of the following closed
conditions. There are $k$ equivariant functionals bounded by $n p_j$
whose evaluation determinant on the tuple has absolute value at
least $1/n$. The bound gives a weak-star compact equicontinuous
set on which equivariance and the determinant condition are jointly
closed. Projection away from this compact set preserves closedness.
\end{proof}

In each application we need only finitely many identities from
Lemma~\ref{lem:enlarge}. We choose parameters common to all of them,
avoiding the old imaginary parts and their negatives. On associated
packets the enlargement adds only pairs of bad-parity singletons
by Lemma~\ref{lem:bad}. It therefore preserves $\mathcal C$ and the
prescribed labels. We never specialize at an exceptional point.

\subsection{Pairs of isotropic lines}
Both restriction arguments lead to a pairing on a single unitary
group. We identify and remove one inducing character, retaining a
nonzero pairing so that we can count repeated occurrences.
In this subsection $H$ denotes the unitary group of a Hermitian
space of dimension $M$. Write $H_i$ for the unitary group after
removing $i$ hyperbolic planes, whenever this is possible. Let
\[
 S=\eta_1\nu^{v_1}\times\cdots\times\eta_r\nu^{v_r}\rtimes T,
             \qquad v_1\geqslant\cdots\geqslant v_r>0,
\]
where $T$ is irreducible tempered and the $\eta_i$ are unitary.
Write $S_{\widehat i}$ for the standard module with just the
$i$-th character deleted. Let $\operatorname{Bil}_H$ denote the
space of continuous invariant bilinear forms and
$\eta^c(z):=\eta(\bar z)$.

\begin{lemma}\label{lem:twoflags}
Let $E$ be a smooth Fr\'echet representation of moderate growth
of $H_1$, and let $\chi$ be unitary. Suppose $u>0$ and
$u\geqslant v_i$ for every $i$. If
$\operatorname{Bil}_H(\chi\nu^u\rtimes E,S)\ne0$, there is an $i$
such that
\begin{equation}\label{eq:erase}
 v_i=u,\qquad \eta_i^c=\chi,\qquad
              \operatorname{Bil}_{H_1}(E,S_{\widehat i})\ne0 .
\end{equation}
In particular, the pairing vanishes for $r=0$.
\end{lemma}

\begin{proof}
We give the details of descent because the fiber $E$ in
Lemma~\ref{lem:plane} is a space of Schwartz sections.

\smallskip
\noindent\emph{Descent on an orbit.}
We realize normalized induction by smooth sections, with the
half modulus in the fiber. A continuous bilinear form on two
such spaces gives a distribution on the product of the flag
varieties, with test sections valued in the completed projective
tensor product of the two fibers. To see this locally, use cutoffs
in trivializing charts and expand a test section in a Fourier
series on a product of boxes. The coefficients decrease rapidly
in every projective seminorm, whereas continuity bounds the form
on pairs of cutoff Fourier modes by a polynomial in the frequencies
times a product of fiber seminorms. The series therefore defines
a continuous functional. Density of sums of elementary tensors
gives uniqueness and hence compatibility on overlaps.

On an orbit $H/R$ with fiber $F$, invariant distributions on
compactly supported test sections correspond to continuous
$R$-maps from $F$ to the density line of character
\[
 \Delta_R(s)=
 \lvert\det(\operatorname{Ad}(s)|_{\mathfrak h/\mathfrak r})\rvert^{-1}.
\]
Indeed, average an $F$-valued test function $f$ on $H$ along the
fibers by $f\mapsto\int_R s f(\,\cdot\, s)\,ds$, using left Haar
measure. This map onto test sections has local right inverses
obtained with a cutoff of integral one on $R$. An invariant
functional pulls back on each fixed fiber vector to a multiple
of Haar measure on $H$. Testing against a fixed function of
integral one gives a continuous linear form on $F$. Replacing
$f(h)$ by $s f(hs)$ multiplies the average by
$\lvert\det(\operatorname{Ad}(s)|_{\mathfrak r})\rvert=\Delta_R(s)$.
Since $H$ is unimodular, the linear form transforms by this
character. Conversely, integrate the resulting density.

To take a normal symbol along a locally closed orbit, remove its
boundary and suppose the distribution is supported on the orbit
in the resulting open set. On a relatively compact chart
continuity bounds the order by some $d$ using a continuous
seminorm on the fiber. The distribution kills sections whose
normal jets through order $d$ vanish. Indeed, multiply by a cutoff
in a shrinking normal tube and apply Taylor's formula in that
seminorm to the derivatives of order at most $d$. Transitivity
gives the same order bound along the orbit. Taking the least
such normal order $k$ and restricting to sections vanishing to
order at least $k$ gives a nonzero functional on the degree-$k$
normal jets. Locally one lifts such jets by homogeneous polynomials
times a cutoff. Thus descent applies with fiber
$F\otimes\operatorname{Sym}^k(N^*)$, where $N^*$ is the
complexified conormal space.

\smallskip
\noindent\emph{The tempered case.}

We induct on $r$. If $r=0$, a nonzero pairing would give a nonzero
functional on $T$ invariant under the unipotent radical of the line
parabolic. Indeed, descend on the isotropic line variety and evaluate
at a suitable vector of $E$. The half modulus is $\nu^{(M-1)/2}$, so
the real exponent on the line is $(M-1)/2-u$. Restrict to the dense space of $K$-finite
vectors of $T$ for a maximal compact subgroup $K$. The normalized
zeroth Jacquet module, formed by taking Lie algebra coinvariants
and twisting by the inverse half modulus, would have exponent $-u$.

This contradicts the tempered exponent criterion in the direction
expanding the line \cite[Definitions~3.1 and 3.5, Remark~3.7]{YD}.
Indeed, the real parts of the minimal-parabolic exponents lie in
the positive root cone. Each exponent for the line parabolic is
the restriction of one of these exponents. By Casselman's
subrepresentation theorem, the corresponding generalized weight
space in the Levi has nonzero Jacquet module for a compatible
minimal parabolic. Now use transitivity of normalized restriction
\cite[pp.~226--227, including the proof of Lemma~3.13]{YD}.
No admissibility of $E$ is needed.

\smallskip
\noindent\emph{The three orbits.}
Suppose $r>0$. Put $v=v_1$, $\eta=\eta_1$ and $S_0=S_{\widehat1}$.
Let $D,L$ be the isotropic lines in the two flag varieties, with
scalars $a,b$ respectively. First restrict to the open orbit.
If that restriction vanishes, remove the diagonal and test the
orbit of distinct orthogonal lines, when present. Only the diagonal
can then remain.

Put $\alpha=(M-1)/2$ and $\beta=(M-3)/2$. After dividing the
orbit density by the two half moduli $\nu(a)^\alpha\nu(b)^\alpha$,
we must match the remaining density in the third column below.
The next two columns describe the product of the inducing characters
and a conormal weight, before the actions on $E$ and $S_0$.
The exponent is that of $\nu$. Pairs of entries refer to $a,b$
in that order. The last column lists the possible indices in
\eqref{eq:erase}.
\begingroup
\small
\setlength{\arraycolsep}{3pt}
\[
\begin{array}{@{}llcccc@{}}
\toprule
 \text{Lines}&\text{Levi}&\text{Density}&
       \text{Unitary part}&\text{Exponent}&\text{Index}\\
\midrule
 D\not\perp L & a,H_1 & 1 & \chi(\eta^c)^{-1} & u-v & i=1\\
 D=L & a,H_1 & 1 & \chi\eta\rho_t & u+v+(p+q)/2+d & \text{none}\\
 D\perp L,\ D\ne L & a,b,H_2 & \nu(ab)^\beta &
            (\chi',\eta') & (u+k/2,v+k/2) & i>1,\ k=0\\
\bottomrule
\end{array}
\]
\endgroup
Here $p,q$ count the two conjugate types in the complexified
conormal directions, $t=p-q$ and $d$ counts factors from the real
central direction on the diagonal. Thus $k=p+q+d$ there. In the
last row $k=p+q$ and
$\chi'=\chi\rho_t$, $\eta'=\eta\rho_{-t}$.

In the first row the lines form a hyperbolic plane, so
$b=\bar a^{-1}$. The stabilizer is reductive and the half moduli
cancel. The scalar must act trivially, forcing $u=v$ and
$\chi=\eta^c$. The pairing on the orthogonal complement gives
\eqref{eq:erase} with $i=1$.

On the diagonal $b=a$ and the density is $\nu(a)^{2\alpha}$.
The normal space is the tangent space to the line variety.
Its filtration has pieces $\operatorname{Hom}(D,D^\perp/D)$
and a real central line on which $a$ acts by $\nu(a)^{-1}$.
Dualizing gives the weights in the second row. Since $u+v>0$,
no graded piece can contribute.

\smallskip
\noindent\emph{Distinct orthogonal lines.}
The stabilizer is the subgroup of the plane parabolic preserving
each line. Its density is $\nu(ab)^{M-2}$ since the quotient of
$\mathrm{GL}_2(\mathbb C)$ by the diagonal torus is unimodular.
This gives the exponent $M-2-\alpha=\beta$ in the third column.
A normal coordinate is the pairing of the lines. Its differential
is onto, as one sees by moving either line towards the dual of
the other. The normal action is $(a\bar b)^{-1}$ or its conjugate,
so the two conormal characters are $a\bar b$ and $\bar a b$.
The unipotent radical acts trivially on this space.

In $D^\perp/D$ let $U_b$ be the unipotent radical for the image
of $L$, and define $U_a$ in $L^\perp/L$ using $D$. The unipotent
radical of the stabilizer maps onto $U_b\times U_a$. Indeed, in a
Witt decomposition $D+L+Z+L^*+D^*$ the two maps from $Z$ to
the lines are independent, as are the diagonal entries of the
skew-Hermitian matrix of size two. The off-diagonal entries
lie in the common kernel.

Choose a conormal monomial on which the symbol is nonzero.
The resulting continuous $H_2$-invariant pairing $B$ on $E,S_0$
satisfies, for $n_b\in U_b$ and $n_a\in U_a$,
\[
\begin{aligned}
 B(n_b b e,w)&=\eta'(b)^{-1}\nu(b)^{\beta-v-k/2} B(e,w),\\
 B(e,n_a a w)&=\chi'(a)^{-1}\nu(a)^{\beta-u-k/2} B(e,w).
\end{aligned}
\]
Let $E_2$ be the quotient of $E$ by the closed linear span of
$n_b b e-\eta'(b)^{-1}\nu(b)^{\beta-v-k/2}e$. Equivalently, we
take normalized $U_b$-coinvariants and then impose the character
$(\eta'\nu^{v+k/2})^{-1}$ on $b$, taking Hausdorff quotients
at both steps. This is a Fr\'echet space. Its $H_2$-action is
smooth because orbit maps descend, and the moderate growth bounds
pass to quotient seminorms. By the first identity and continuity,
$B$ vanishes on the closed space of relations in its first variable.
The quotient map is open, so $B$ descends to a nonzero jointly
continuous pairing on $E_2$ and $S_0$.

The half modulus for the line parabolic in $H_1$ is $\nu^\beta$.
Denote this parabolic with unipotent radical $U_a$ by $P_a$.
The second identity
makes $B$ transform by the density $\nu^{2\beta}$ after the first
fiber is twisted by $\chi'\nu^{\beta+u+k/2}$. Thus for a section
$F$ in the normalized induction and $w\in S_0$ we have a pairing
\[
 (F,w)\longmapsto\int_{H_1/P_a} B(F(g),g^{-1}w)
 \quad\text{in}\quad
 \operatorname{Bil}_{H_1}(\chi'\nu^{u+k/2}\rtimes E_2,S_0).
\]
The integrand is a density, and the pairing is continuous by
compactness and continuity of $B$. To see that it is nonzero,
choose fiber vectors with nonzero pairing. Extend the first to a
local section and keep the second fixed. After a scalar rotation,
the real part of the density is positive near the base point.
Multiplying the section by a nonzero nonnegative cutoff supported
there gives a nonzero integral.

Induction gives $u+k/2=v_i$ for some $i>1$. Since $v_i\leqslant u$,
we have $k=0$, hence $\eta'=\eta$ and $\chi'=\chi$. We also obtain
$\eta_i^c=\chi$ and a nonzero pairing of $E_2$ with
$(S_0)_{\widehat i}$. Pull it back to $E$. The character
$\eta^{-1}\nu^{\beta-v}$ on the quotient combines with the
inducing character $\eta\nu^{\beta+v}$ to give the density
$\nu^{2\beta}$ in $b$. A second integration, with the same local
nonvanishing test, gives the required pairing with
$\eta\nu^v\rtimes(S_0)_{\widehat i}$. Neither integration requires
extending a distribution from a nonclosed orbit.
\end{proof}

\subsection{Shortening a longest block}
For irreducible $\sigma$ let $L(\sigma)$ be the largest positive
real exponent in its Langlands data, or zero if $\sigma$ is tempered.

\begin{lemma}\label{lem:line}
Let $\chi$ be unitary, $s\geqslant0$ and $\sigma$ irreducible.
For $\pi_0$ irreducible and $s\geqslant L(\sigma)$ we have
\begin{equation}\label{eq:line}
                m(\chi\nu^s\rtimes\pi_0,\sigma)=m(\pi_0,\sigma).
\end{equation}
The upper bound by the right side holds for any finite-length
$\pi_0$ if $s+1/2>L(\sigma)$. It also holds if $s+1/2=L(\sigma)$
and no character $\eta\nu^{L(\sigma)}$ in the standard module of
$\sigma$ has $\eta^c=\chi$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:enlarge} to both sides of \eqref{eq:line}
with the same auxiliary characters. We can make the Hermitian
space for $\chi\nu^s\rtimes\pi_0$ one dimension larger than the
space for $\sigma$. The auxiliary characters on the first group
commute past $\chi\nu^s$ by \eqref{eq:commute}. On the second group
our choice of imaginary parts and \eqref{eq:commute} allow us to move
them into the tempered core of the standard module. The new core
is irreducible by tempered induction \cite[\S5.3.2]{Ichino}. Thus the enlarged second
representation is a quotient of a standard module with the same
positive exponents. We use the same symbols for the enlarged data.

The closed orbit, when present, consists of the isotropic lines
in the second space. Pull back a period supported there to the
standard module on the second side and take its highest normal
symbol. The ratio of half moduli contributes $1/2$. The normal
coordinate is a map from the line to the complementary line,
so a conormal monomial of degree $k$ adds $k/2$. The symbol gives
a pairing as in Lemma~\ref{lem:twoflags} with
$u=s+(1+k)/2$. If $s+1/2>L(\sigma)$, then $u$ exceeds all the
available exponents. At the boundary $s+1/2=L(\sigma)$ the only
possible degree is zero, when the character is still $\chi$.
The hypothesis on $\eta^c$ rules out this case as well.

Restriction to the open orbit is therefore injective on periods
with the original second representation. An isotropic line there
has a unique generator $e+y$ for a fixed complementary vector $e$,
where $(y,y)=-(e,e)$. Its stabilizer in the second group is the
unitary group of $y^\perp$ in the second space, precisely the group
of $\pi_0$. It acts trivially on the line. Both groups are unimodular,
so descent gives the upper bound. For \eqref{eq:line} use
\eqref{eq:lift} for the reverse inequality.
\end{proof}

Consider the Langlands data of a distinguished pair of irreducible
representations. We can delete any inducing character whose real
exponent is positive and maximal over the two lists. The remaining
quotients still admit a period. Indeed, put the character first and
take the Langlands quotient for the remaining data. The intermediate
induction is a nonzero quotient of the original standard module,
so its unique simple quotient is the original Langlands quotient.
Pull the period back to this induction and apply \eqref{eq:line}.
In particular we may \emph{shorten} any longest
block $[x,j]$ with $j\geqslant2$ to $[x,j-2]$, omitting a
block of length zero.
For bad parity we shorten its mate as well, deleting the two
positive characters successively. In $X$ this changes only the counts
$X_j$ at the affected centers, and similarly for $Y$.

\subsection{Induction from an isotropic plane}
The two exponents of $D_2(\chi\nu^u)$ are $u+1/2$ and $u-1/2$.
The next lemma forces their midpoint $u$ to occur on the other side.
\begin{lemma}\label{lem:plane}
Let $\dim V=N$ and $\dim W=N-1$, and take $S$ as in
Lemma~\ref{lem:twoflags} on $\mathrm U(W)$. Let $u>0$ with $u\geqslant v_i$ for all $i$.
For any finite-length $R$ and unitary $\chi$,
\[
          m(D_2(\chi\nu^u)\rtimes R,S)>0
\]
implies that some $i$ satisfies $v_i=u$, $\eta_i^c=\chi$ and
$m(R,S_{\widehat i})>0$.
\end{lemma}

\begin{proof}
The closed orbit, when present, consists of the isotropic planes in
the smaller space. The half modulus for an isotropic $a$-plane in dimension $N$
is $\nu(\det)^{(N-a)/2}$. Thus on the smaller plane parabolic the
general linear factor in a normal symbol of order $k$ is of the form
\[
 D_2(\chi\nu^{u+1/2})\otimes
 \operatorname{Sym}^p(\mathbb C^2)\otimes
 \operatorname{Sym}^q(\overline{\mathbb C^2}),\qquad p+q=k.
\]
The symmetric powers come from the dual of the maps from the plane
to the complementary line. The finite-dimensional representation
displayed here is a quotient of a principal series whose first real
exponent is $u+1+k/2$. Indeed, add $(1/2,-1/2)$ to the two highest
weights $(p,0)$ and $(q,0)$ and take the mean of the first entries
before the determinant twist. Pulling back to this principal series
and inducing in stages contradicts Lemma~\ref{lem:twoflags}.

On the open orbit the plane meets the smaller space in an isotropic
line $D$. Modulo $D$ it is generated by $e+y$ with $y$ in
$D^\perp/D$ in the smaller space and $(y,y)=-(e,e)$. The scalar $a$
on $D$ acts by $a$ on the determinant of the plane. The line
radical acts trivially on the orthogonal quotient of the plane.
The two half moduli on $a$ are both $\nu(a)^{(N-2)/2}$.

Let $H$ be the smaller group. The possible $y$ form a homogeneous
space for $H_1$ with stabilizer the group of $R$. Write $E$ for the
space of Schwartz sections of the bundle with fiber $R$ over this
homogeneous space.
By Chen and Sun \cite[Propositions~6.3 and 6.7]{CS}, $E$ realizes
Schwartz induction and is a smooth Fr\'echet representation of
moderate growth. Since the two half moduli agree, the Schwartz
sections on the open orbit give $\chi\nu^u\rtimes E$ on $H$.
Indeed, take Nash charts on the compact line variety. Over a compact
subset of a chart the sections are smooth families of Schwartz
sections in $y$, with uniform bounds for all Schwartz seminorms of
all base derivatives. Conversely, these bounds and compact support
in the chart imply the Schwartz estimates on the product. A finite
partition of unity gives the identification. Extension by zero from the open orbit is
continuous \cite[(39) and Proposition~6.4]{CS}.
Since the pairing cannot be supported on the closed orbit, it is
nonzero on compactly supported test sections of the open orbit.
Lemma~\ref{lem:twoflags} gives the required character and a nonzero
pairing of $E$ with $S_{\widehat i}$. Its restriction to compactly
supported sections is nonzero by density. Descent on the space of
$y$ now gives $m(R,S_{\widehat i})>0$, since $H_1$ and the stabilizer
are both unimodular. The dimensions are now $N-4,N-3$.
\end{proof}

\subsection{The inequalities for blocks of length at least four}
A block of length at least four supplies two consecutive positive
exponents. We group the corresponding characters into determinant
factors so that Lemma~\ref{lem:plane} can be applied once for
each copy of the block.

\begin{proposition}\label{prop:long}
If $d(A,B)>0$, then $X_j(x)\leqslant Y_{j-1}(x)$ for all
$j\geqslant4$ and all $x$, and likewise with $X,Y$ interchanged.
\end{proposition}

\begin{proof}
Shorten longest blocks until all lengths are at most $j$, and then
shorten the blocks of length $j$ on the second side. This leaves
$m=X_j(x)$ blocks $[x,j]$ and $Y_{j-1}(x)$ blocks $[x,j-1]$ on the
respective sides. Suppose $m>0$, and put
\[
                  \chi=\chi_x,\qquad s=(j-1)/2,\qquad u=s-1/2 .
\]
The inducing data on the first side contain $m$ copies of $\chi\nu^s$ and
at least $m$ copies of $\chi\nu^{s-1}$. Both exponents are positive.
Move these two sets of $m$ characters to the front in that order.
The second set crosses only characters at $s-1/2$ and characters at
$s$ with different unitary parts. These are isomorphisms by
\eqref{eq:commute}.

Let $P$ be the resulting standard module of
$\mathrm{GL}_{2m}(\mathbb C)$ at the front and $R$ the remaining
data. We claim that
\begin{equation}\label{eq:detquot}
            D_2(\chi\nu^u)^{\times m}\twoheadrightarrow
                    \operatorname{LQ}(P).
\end{equation}
After twisting off $\nu^u$ the left side is unitary and hence
semisimple. In \eqref{eq:weyl} for $b=2$ the identity term has
exponents $1/2,-1/2$ and the other term has exponents $0,0$.
In the product the unique term of largest norm is the corresponding
twist of $P$, with coefficient one. Triangularity as in
Lemma~\ref{lem:bad} proves \eqref{eq:detquot}. This argument avoids
interchanging identical characters at exponents differing by one.

The first standard module maps onto $\operatorname{LQ}(P)\rtimes R$,
which in turn maps onto the specified quotient. Pull the period
back along \eqref{eq:detquot} on the first side and to the standard
module $S$ on the second. By Lemma~\ref{lem:enlarge} we can make
the first space one dimension larger than the second. Move the new
spherical characters past the determinant factors on the first
side and into the tempered core on the second. Lemma~\ref{lem:plane}
removes one determinant factor and one character $\eta\nu^u$ of $S$
with $\eta^c=\chi$.

Repeat this operation $m$ times, enlarging the first space by
one hyperbolic plane after each reversal of the dimensions as
needed. Only the remaining positive list of $S$ matters, since no
new character has positive exponent. In the original list at $u$
the number of occurrences of $\eta^c=\chi_x$ is exactly
$Y_{j-1}(x)$. Indeed the list of unitary parts is stable under
$\eta\mapsto(\eta^c)^{-1}$, so its conjugates give the same
multiset as its inverses. After a deletion we keep the actual
remaining list. This proves $m\leqslant Y_{j-1}(x)$.
\end{proof}

\section{Translation of Bessel periods and a relative Capelli identity}\label{sec:translation}

A block of length three has only one positive exponent, so the
determinant argument in Proposition~\ref{prop:long} stops here.
We now follow a period as a single Harish-Chandra coordinate moves
by one. The results of this section hold for arbitrary irreducible
representations of the real unitary groups.

We compare two pole orders. The first, for the resolvent of a
matrix of Lie algebra operators, measures how often a coordinate
can move before translation gives zero. The second comes from
applying the period to the last row of the resolvent. When the
two pole orders agree and are positive, the period reaches the simple
socle of the translate.

\subsection{Translation strings and pole orders}
Work in the category of finite-length Harish-Chandra modules for
$\mathrm U(p,q)$, $N=p+q$. Write $h_\pi(x)$ for the multiplicity of
$x$ in the Harish-Chandra coordinates of an irreducible $\pi$.
For a fixed $x$ let $E_x$ be tensor product with
$D=(\mathbb C^N)^*$ followed by projection to the generalized
infinitesimal character in which one $x$ has become $x-1$.
Let $F_x$ be the reverse operation with $D^\vee$. Each functor is
zero on a block if the coordinate it must move is absent. We take
$E_x^0=F_x^0=\mathrm{Id}$ and count the pole order at a regular
point as zero. Set
\[
 r_\pi(x):=\max\{j\geqslant0:E_x^j\pi\ne0\},\qquad
 d_\pi(x):=h_\pi(x)-r_\pi(x).
\]
Thus $d_\pi(x)$ counts how many copies of $x$ cannot be moved by
successive applications of $E_x$.

Let $E_{ij}$ be the matrix units of $\mathfrak{gl}_N(\mathbb C)$.
On $D\otimes\pi$ use the matrix
$\mathsf A=(E_{ij})_{1\leqslant i,j\leqslant N}$, whose entries
act on $\pi$.

\pagebreak
\begin{proposition}\label{prop:string}
Put $h=h_\pi(x)$, $k=h_\pi(x-1)$, $r=r_\pi(x)$ and
$a=x+(N-1)/2$. The generalized $a$-eigenspace of $\mathsf A$ is
$E_x\pi$, and the pole order of $(z-\mathsf A)^{-1}$ at $a$ is $r$.
The maximum number of applications of $F_x$ to $\pi$ is
$k-d_\pi(x)$.

If $r>0$, then $E_x\pi$ has isomorphic simple head and socle.
Its socle is
\begin{equation}\label{eq:socle}
             \pi'=\operatorname{im}
                \bigl((\mathsf A-a)^{r-1}|_{E_x\pi}\bigr).
\end{equation}
We have $d_{\pi'}(x)=d_\pi(x)$, and the simple head and socle
of $F_x\pi'$ are both isomorphic to $\pi$. At the last nonzero
step $E_x^r\pi$ is a direct sum of $r!$ copies of the simple
obtained by taking the socle at each step. The corresponding
assertions on simple constituents hold in the reverse direction.
\end{proposition}

\begin{proof}
We verify the hypotheses of the $\mathfrak{sl}_2$-categorification
of Chuang and Rouquier \cite[\S\S5.1.1 and 5.2.1]{CR}. Our
objects have finite length, and each simple object has endomorphism
ring $\mathbb C$ by Schur's lemma. Write $E=E_x$ and $F=F_x$.
Tensor product and primary projection are exact, and tensor
adjunction makes $E$ and $F$ biadjoint. Choose a coherent family
$\Theta$ taking the value $[\pi]$ at the coordinate list $\lambda$
\cite[Definition~16.3 and Theorem~16.6]{AVTV}. By the tensor identity for coherent
families,
\[
 [E]\Theta(\lambda)=\sum_{\lambda_i=x}\Theta(\lambda-e_i),
 \qquad
 [F]\Theta(\lambda)=\sum_{\lambda_i=x-1}\Theta(\lambda+e_i).
\]
In the commutator the terms moving different entries cancel.
Thus $[E][F]-[F][E]$ acts by $k-h$, and $[E]$ raises this weight
by two. Only finitely many infinitesimal characters occur with
the other entries and $h+k$ fixed, each with finitely many simple
classes. This gives the required locally finite action.

The split Casimir $\Omega=\sum E_{ij}\otimes E_{ji}$ on
$D\otimes\pi$ is $-\mathsf A$. The Casimir scalar at $\lambda$ is
$\sum\lambda_i^2-\lVert\rho\rVert^2$, and the scalar on $D$ is $N$.
Consequently the generalized eigenvalue for a move at $x$ is
$((x-1)^2-x^2-N)/2=-a$. Distinct coordinates give distinct
eigenvalues. Exactness of generalized eigenspace projection and
a composition series identify the eigenfunctor on every finite-length
object. In particular $\Omega+a$ is locally nilpotent on $E$.
On two copies of $D$ the split Casimir is the transposition $T$.
It satisfies the braid relation and $T^2=1$. On the triple tensor
product we have $1\Omega=\Omega_{23}$ and
$\Omega1=\Omega_{12}+\Omega_{13}$, where the indices specify
the two tensor factors. Since $\Omega_{12}=T$, we get
\[
                     T(1\Omega)T=\Omega1-T .
\]
In particular $T$ preserves symmetric polynomials in the two
commuting Casimir operators, hence their simultaneous generalized
eigenspace with both eigenvalues $-a$. This is $E^2$. The required
relations hold with $q=1$.

The results of Chuang and Rouquier
\cite[Lemma~5.12, Proposition~5.20 and \S3.3]{CR} now give the
simple head and socle and, for $r>0$,
\[
        \operatorname{End}(E\pi)=\mathbb C[L]/(L^r),
                      \qquad L=\mathsf A-a .
\]
Here the generator is the shifted Casimir up to sign. Thus the
pole order is $r$. The map from $E\pi$ onto its head followed by
inclusion in its socle is nonzero and killed by $L$. It must be
a multiple of $L^{r-1}$, which proves \eqref{eq:socle}.

In each irreducible $\mathfrak{sl}_2$ summand, the reverse
length minus the forward length at a weight equals that weight.
The same summands therefore maximize both lengths. For $[\pi]$
the reverse length is $r+k-h$. By exactness and finite length,
a translated object is nonzero precisely when its class is nonzero.
Passing to the simple socle decreases the forward length by one
and preserves the sum of the two lengths \cite[Lemma~5.12]{CR}.
Since $h$ also decreases by one, $d_\pi(x)$ is unchanged. The inverse
assertion follows by adjunction, and the last step follows from
the simplicity of the maximal divided power
\cite[Proposition~5.20(a)]{CR}.
\end{proof}

By the exact Casselman--Wallach equivalence these statements apply
also to the smooth globalizations, with closed images. Duality
interchanges the two directions and negates the coordinates. In
particular,
\begin{equation}\label{eq:dual}
       h_{\sigma^\vee}(x)=h_\sigma(-x),\qquad
       d_{\sigma^\vee}(x)=d_\sigma(1-x).
\end{equation}

\subsection{The last row of the resolvent}
Assume that $\dim V=N$ and $\dim W=N-1$. Let $\pi,\sigma$ be
irreducible and put $\omega=\sigma^\vee$. A nonzero period gives
an intertwining map $T$ from $\pi$ to the distribution globalization
of $\omega$. Its image is weak-star dense, since the annihilator
in $\sigma$ is a proper closed invariant subspace. Enveloping
algebra identities hold on this globalization by weak continuity
and density of the $K$-finite vectors.

Let $\lambda,\mu$ be the Harish-Chandra coordinates of
$\pi,\omega$, and put
\[
 P_\pi(z):=\prod_i\bigl(z-\lambda_i-(N-1)/2\bigr),\qquad
 P_\omega(z):=\prod_j\bigl(z-\mu_j-(N-2)/2\bigr).
\]
Write $\mathsf B$ for the upper left block of $\mathsf A$ of size
$N-1$ and $\mathsf B_\omega$ for its action on the target. Put
\[
 R(z):=(z-\mathsf A)^{-1}
      =\begin{pmatrix}R_{11}&R_{12}\\ R_{21}&R_{22}\end{pmatrix},
 \qquad R_\omega(z):=(z-\mathsf B_\omega)^{-1},
\]
where $R_{22}$ is the last entry. We apply $T$ entry by entry.
For $N=1$ we use $P_\omega=1$, $h_\omega=d_\omega=0$ and empty
upper blocks. In that case the row consists just of $R_{22}$.

The last entry alone compares coordinate multiplicities.
The full row also compares the lengths of the translation strings.
When the row has a pole, its leading coefficient gives a period
on the image of a power of the nilpotent part.

\begin{lemma}\label{lem:row}
At $a=x+(N-1)/2$ let $\ell$ be the maximum pole order in the
row $T(R_{21},R_{22})$, zero if the row is regular. Then
\begin{equation}\label{eq:row}
 r_\pi(x)\geqslant\ell\geqslant
 \max\bigl\{0,\ h_\pi(x)-h_\omega(x-1/2),\
                 d_\pi(x+1)-d_\omega(x+1/2)\bigr\}.
\end{equation}
If $\ell>0$, the restriction of $T$ composed with last-coordinate
projection gives a nonzero period with $\sigma$ on
$\operatorname{im}((\mathsf A-a)^{\ell-1}|_{E_x\pi})$.
\end{lemma}

\begin{proof}
We first fix the shift in the Capelli identity. In the exterior
algebra with basis $e_i$ put
$\xi_j(z)=\sum_i e_i(z\delta_{ij}-E_{ij})$. The matrix unit
relations give
\[
                 \xi_i(z-1)\xi_j(z)=-\xi_j(z-1)\xi_i(z).
\]
The top coefficient of $\xi_1(z-N+1)\cdots\xi_N(z)$ is alternating
in the columns. Under conjugation the row and column determinants
cancel, so this coefficient is central. On a highest weight vector
the rightmost moved column of a nonidentity permutation acts by
a strictly upper triangular matrix unit. The diagonal term therefore
gives precisely $P_\pi(z)$ under the Harish-Chandra isomorphism.
Replacing the final column by column $j$ and expanding at the right
gives cofactors $c_i(z)$ with
\[
             \sum_i c_i(z)(z\delta_{ij}-E_{ij})
                              =\delta_{Nj}P_\pi(z).
\]
Multiplying on the right by $R(z)$, initially at infinity, identifies
the last row of $P_\pi(z)R(z)$. In its last entry the minor is the
Capelli polynomial of the smaller algebra at $z-1$. Thus
\begin{equation}\label{eq:ratio}
        T R_{22}(z)=t(z)T,\qquad t(z)=P_\omega(z-1)/P_\pi(z).
\end{equation}
This proves the first two lower bounds in \eqref{eq:row}. The upper
bound follows from Proposition~\ref{prop:string}. In particular
\begin{equation}\label{eq:mid}
                         d_\pi(x)\leqslant h_\omega(x-1/2).
\end{equation}

The last lower bound uses the rest of the row. Set
\[
 u=(E_{iN})_{i<N},\qquad C=Tu,\qquad
 S=T R_{11},\quad H=T R_{21},\quad Z=T R_{22}.
\]
The identities $[u_i,R_{22}]=(R_{12})_i$ and
$[u_i,(R_{21})_j]=(R_{11})_{ij}-\delta_{ij}R_{22}$ follow by
commuting with the resolvent. From $(z-\mathsf A)R=1$ and
\eqref{eq:ratio} we obtain
\begin{align}
 (z-1-\mathsf B_\omega)T R_{12}&=t(z)C,\label{eq:column}\\
 (z-\mathsf B_\omega)S&=T I+C R_{21},\label{eq:upper}\\
 (z-1-\mathsf B_\omega)S&=(T-Z)I+(H_j u_i)_{i,j<N}.\label{eq:shifted}
\end{align}
In the last equation $u_i$ acts before $H_j$. Replace $z$ by
$z+1$ in \eqref{eq:column}. We obtain
$T R_{12}(z+1)=t(z+1)R_\omega(z)C$.
At $a$ the pole order of $R(z+1)$ is $r_\pi(x+1)$.
The denominator and numerator of $t(z+1)$ vanish to orders
$h_\pi(x+1)$ and $h_\omega(x+1/2)$, respectively. Thus
$R_\omega(z)C$ has pole order at most
\[
                 v=h_\omega(x+1/2)-d_\pi(x+1)\geqslant0
\]
by \eqref{eq:mid}.

Let $Q$ be the generalized $a$-eigenprojection of $\mathsf B_\omega$.
If $Q=0$ the last lower bound follows from \eqref{eq:mid}.
On its image $z-1-\mathsf B_\omega$ is invertible near $a$.
Equation~\eqref{eq:shifted} bounds the pole order of $QS$ by $\ell$,
so \eqref{eq:upper} gives the same bound for $QC R_{21}$.
Consequently $QC$ annihilates the coefficients of $(z-a)^{-j}$
in $R_{21}$ for every $j>\ell$. Let $\widetilde R_{21}$ be the row
obtained by deleting just these terms. Since $Q$ commutes with
$R_\omega$, \eqref{eq:upper} gives
\[
       Q R_\omega(z)T=QS-Q R_\omega(z)C\widetilde R_{21}.
\]
The left side has pole order exactly $r_\omega(x+1/2)$ by weak-star
density. The right side has order at most $\ell+v$. Substituting
$r_\omega(x+1/2)=h_\omega(x+1/2)-d_\omega(x+1/2)$ proves the
last inequality in \eqref{eq:row}.

Finally let $P$ be the generalized $a$-eigenprojection of
$\mathsf A$ and $p_N$ the last-coordinate projection. If $\ell>0$,
the coefficient of $(z-a)^{-\ell}$ in the row is the nonzero map
$T p_N(\mathsf A-a)^{\ell-1}P$. Since $p_N$ intertwines the smaller
group, $T p_N$ restricts to a nonzero intertwining map on the stated
image. This gives the required period.
\end{proof}

\begin{corollary}\label{cor:period-equivalence}
Suppose $h_\pi(x)>d_\pi(x)=h_\omega(x-1/2)$. For the simple
$\pi'$ in \eqref{eq:socle},
\[
                     m(\pi,\sigma)>0
              \quad\Longleftrightarrow\quad m(\pi',\sigma)>0 .
\]
\end{corollary}

\begin{proof}
In the forward direction \eqref{eq:row} forces $\ell=r_\pi(x)>0$.
Apply Lemma~\ref{lem:row} and \eqref{eq:socle}. For the converse
apply the forward implication to the pair twisted by
$g\mapsto{}^tg^{-1}$ on both groups. In a diagonal signature basis
this automorphism preserves the subgroup, negates the coordinates
and interchanges the defining representation with its dual.
For the twist of $\pi'$ the multiplicity at $1-x$ is
$h_\pi(x-1)+1>d_\pi(x)$. Its value of $d$ is still $d_\pi(x)$
by Proposition~\ref{prop:string}. The opposite multiplicity is
$h_\omega(x-1/2)=d_\pi(x)$, as required for the reverse step.
Its simple socle gives back $\pi$ after untwisting.
\end{proof}

\section{Rank bounds on partial flag varieties}\label{sec:orbits}

For a suitable conormal vector on a partial flag variety, the
rank of one map counts the blocks crossing two adjacent levels.
The rank of a composite counts those crossing three consecutive
levels. Relating these ranks to $d_\pi(x)$ will explain the
restriction on singletons in Proposition~\ref{prop:test}.

\subsection{Orthogonal orbits and component-group characters}
First assume that all coordinates belong to
$\Lambda_N:=(N-1)/2+\mathbb Z$. Take the partial flag variety with
steps of sizes $h_\pi(x)$ in decreasing order of $x$. We write
$\mathcal F_{\geqslant x}$ for the subspace of dimension
$\sum_{y\geqslant x}h_\pi(y)$ in a flag $\mathcal F$. We call
this subspace the \emph{prefix} through $x$. Set
$\operatorname{gr}_x\mathcal F:=\mathcal F_{\geqslant x}/
\mathcal F_{\geqslant x+1}$, allowing this quotient to be zero.

In the parametrization of Adams, Barbasch and Vogan, the
centralizer of the Langlands parameter is a Levi subgroup of the
geometric stabilizer \cite[Proposition~6.17]{ABV}. In particular
the two component groups agree. We use the description for pure
inner forms by Deng, Huang, Xu and Zhao
\cite[Proposition~2.2 and Lemmas~2.7(2)--(3), 2.10--2.11]{DHXZ}.
A geometric parameter consists of an $\mathrm O_N(\mathbb C)$-orbit
on this flag variety and an irreducible equivariant local system
on the orbit. Equivalently, one may use the action of the block
upper triangular parabolic on invertible symmetric matrices by
congruence. In a basis adapted to the flag each orbit has a
symmetric permutation matrix as representative. The numbers of
pairs between distinct levels and of fixed points at each level
determine the orbit. Successive differences of the ranks of the
pairings of prefixes recover these numbers.

In this description an inducing character $\chi_y\nu^s$ with
$s>0$ exchanges the entries at $y+s$ and $y-s$. A core character $\chi_y$ gives a fixed point at $y$.
Each exchanged pair of spaces contributes a connected general linear
factor of the stabilizer. For $f>0$ fixed points at $y$ there is
one factor $\mathrm O_f(\mathbb C)$. Write $\eta_y=1$ for its
trivial character and $\eta_y=-1$ for its determinant character.
Thus a repeated fixed entry gives a single sign, just as a repeated
character of the tempered core gives a single generator of the
component group. To compare the two parametrizations, we need to
identify these signs in the chosen Whittaker normalization.

\begin{lemma}\label{lem:labels}
These signs are the characters of the tempered core. If the fixed
entries are $y_1\geqslant\cdots\geqslant y_b$ with multiplicity,
the Hermitian sign of the $i$-th entry is $(-1)^{i-1}\eta_{y_i}$.
Each exchanged pair contributes a hyperbolic plane.
\end{lemma}

\begin{proof}
To fix the normalization at repeated entries, put the $b$ fixed
entries first in the dual Cartan, in the indicated order, followed
by adjacent exchanged pairs. This conjugation preserves the
determinant characters. Use an orthogonal basis in each fixed
space and dual bases on each pair. In additive coordinates the dual
involution is the negative of the permutation, and the original
involution $\tau$ is the permutation. This is the standard form of Adams and Afgoustidis
\cite[Definition~4.1]{AA}. In the centralizer of the restriction to
$\mathbb C^\times$ the diagonal torus is maximally split for inverse
transpose on each fixed space. On two exchanged factors its
anti-invariant part projects onto a maximal torus of either factor.
The real roots of the dual involution involve only the ordered
fixed entries.

The fixed subgroup of the dual torus has one sign at each fixed
entry and a connected factor for each exchanged pair. Its map to
$\pi_0\mathrm O_f(\mathbb C)$ multiplies the $f$ signs. Pullback
thus assigns the same character to every copy at $y$.
In the construction of Adams and Afgoustidis
\cite[(4.4)--(4.5), (4.14)--(4.15) and Proposition~4.17]{AA},
each nontrivial character multiplies the corresponding entry of the
strong involution by $-1$. Their base point is
$\exp(i\pi\rho^\vee)\sigma_\tau\xi_\gamma$ \cite[(4.11)]{AA}. The inner class is
compact and the Tits representative acts only on the final $N-b$
positions. Dividing out the common scalar $i^{N-1}$ gives the base
signs $(-1)^{i-1}$ at the fixed entries and one positive and one
negative direction on each exchanged pair.

In passing to the Levi, the correction for real roots
\cite[(5.5) and \S5.2]{AA} involves only the exchanged entries.
The compact Cartan parameters are therefore $y_i$ with the signs
just computed. At a tie the signs alternate, so the singular
simple imaginary roots are noncompact, as required in the
Langlands classification \cite[Theorem~6.1(6)]{AVTV}
(see also Adams and Afgoustidis \cite[Remark~4.19]{AA}). This recovers Ichino's parametrization
of limits of discrete series \cite[\S5.3.1]{Ichino}. See also
the comparison of the tempered correspondences by Arancibia Robert
and Mezo \cite[Theorem~1.1 and Corollary~5.10]{ARM}.
\end{proof}

The calculation of the core label applies also to the mixed
parameters of Section~\ref{sec:periods}. List the good fixed
characters first as above. A character of nonzero real exponent
and its conjugate dual add exchanged entries. The same holds for a
pair of distinct conjugate duals in the core. For a conjugate
self-dual character of the wrong sign, use a symplectic basis of its multiplicity space,
ordered in pairs. The involution on diagonal coordinates is again
negative interchange on each pair. This torus is maximally split
for the involution, since the joint eigenspaces of a commuting
semisimple family of self-adjoint endomorphisms of a symplectic
space are nondegenerate and hence even-dimensional. These extra
factors are connected and the calculation on the first entries
is unchanged. The zero-exponent pairs give precisely Ichino's
tempered induction \cite[\S5.3.2]{Ichino}. The positive exponents
then give the standard module with this core in the construction
of Adams and Afgoustidis \cite[\S5.2]{AA}.

Return to the lattice $\Lambda_N$. For a complete Langlands
parameter $\xi$ let $C_\xi$ be its orbit,
$\mathcal L_\xi$ its local system, and $\mathcal P_\xi$ the middle
extension of $\mathcal L_\xi[\dim C_\xi]$. Write $M_\xi,J_\xi$ for
the standard module and its quotient. The geometric pairing of Adams,
Barbasch and Vogan \cite[Definition~1.22(c) and Theorem~1.24]{ABV}
in the formulation for pure inner forms
\cite[(2.3) and Theorem~2.4]{DHXZ} gives
\begin{equation}\label{eq:stalk}
 [M_\xi:J_\zeta]=\frac{e(G_\xi)}{e(G_\zeta)}
   \sum_j(-1)^{j-\dim C_\zeta}
   [\mathcal H^j(\mathcal P_\zeta)|_{C_\xi}:\mathcal L_\xi].
\end{equation}
Here $G_\xi$ is the real form on which $J_\xi$ is defined and
$e(G_\xi)$ is its Kottwitz sign. To check the signs, take the
unshifted extension by zero of $\mathcal L_\xi$ as the geometric
standard basis element. It pairs with $M_\xi$ by $e(G_\xi)$,
while $\mathcal P_\zeta$ pairs
with $J_\zeta$ by $(-1)^{\dim C_\zeta}e(G_\zeta)$. All off-diagonal
pairings in the respective bases vanish. Expanding the pairing of
$M_\xi$ with $\mathcal P_\zeta$ in the two bases gives
\eqref{eq:stalk}. Deng, Huang, Xu and Zhao \cite[before (2.3)]{DHXZ}
shift each geometric standard basis element by its orbit dimension.
This changes its coefficient and its pairing by the same sign. The shift from
the parameter space to the flag variety is common to all strata and cancels.

\subsection{Translation along the flag correspondence}
The two flags in a translation differ at one step. By representing
cotangent vectors on both flags by the same endomorphism we can
bound the number of times that step can change.

Let $\mathcal S_\pi$ be the singular support of the simple perverse
sheaf corresponding to $\pi$. A cotangent vector at $\mathcal F$ is given, via
the trace form, by an endomorphism $Z$ satisfying
\[
           Z\mathcal F_{\geqslant y}\subset
                                    \mathcal F_{\geqslant y+1}.
\]
For real cotangent vectors we take the real part of the trace
pairing. The covector annihilates the orbit directions precisely when
$Z$ is self-adjoint for the symmetric form. Define, for $j=1,2$,
\[
 R_j(\pi,x):=\max_{(\mathcal F,Z)\in\mathcal S_\pi}
       \operatorname{rank}\bigl(\operatorname{gr}_{x-j}\mathcal F
                \xrightarrow{Z^j}\operatorname{gr}_x\mathcal F\bigr).
\]

\begin{lemma}\label{lem:transfer}
Let $\pi'$ be any simple constituent of $E_x\pi$. For every
$(\mathcal F,Z)\in\mathcal S_\pi$ there is a point
$(\mathcal F',Z)\in\mathcal S_{\pi'}$ obtained by replacing
$\mathcal F_{\geqslant x}$ by a hyperplane containing
$\mathcal F_{\geqslant x+1}$ and leaving the other steps unchanged.
In particular,
\begin{equation}\label{eq:rank}
                           R_1(\pi,x)\leqslant d_\pi(x).
\end{equation}
\end{lemma}

\begin{proof}
Let $\mathcal X$ and $\mathcal X'$ be the flag varieties before
and after lowering $x$. Consider the incidence variety
\[
 \mathcal X \xleftarrow{\ p\ } \mathcal I \xrightarrow{\ q\ } \mathcal X',
 \qquad
 \mathcal F_{\geqslant x+1}\subseteq\mathcal F'_{\geqslant x}
 \subset\mathcal F_{\geqslant x}\subseteq\mathcal F_{\geqslant x-1}.
\]
The flags agree elsewhere and the middle inclusion has codimension
one. Both projections are smooth and projective. The fibers of $p$
parametrize hyperplanes in $\operatorname{gr}_x\mathcal F$ and
those of $q$ parametrize lines in $\operatorname{gr}_{x-1}\mathcal F'$.

Under the geometric pairing the adjoints on sheaf classes are
\[
\begin{aligned}
 E_x^*&=Rp_*q^* &&\text{from $\mathcal X'$ to $\mathcal X$},\\
 F_x^*&=Rq_*p^* &&\text{from $\mathcal X$ to $\mathcal X'$}.
\end{aligned}
\]
We use only the translation formula for real groups
\cite[Theorem~4.1 and Lemma~A.9]{DHXZ}. In either direction
translation factors on Grothendieck groups through the common
refinement. Indeed, order the coordinates $\lambda$ decreasingly
and let $j$ be the last index at $x$.
The endpoints are $\lambda$ and $\lambda-e_j$. The weight
$\lambda+e_1+\cdots+e_{j-1}$ separates the $j$-th position
from the other copies of both $x$ and $x-1$. Its Weyl stabilizer
is exactly the intersection of the two endpoint stabilizers.
Thus the index in the composition formula
\cite[Proposition~A.10]{DHXZ} is one. For comparable flags
Deng, Huang, Xu and Zhao \cite[Propositions~2.2.1 and A.1.2]{DHXZtrans}
identify the adjoints with pullback and proper pushforward.
A common integral determinant twist puts all coordinates in
the positive range without changing the flags or the translation.

Write $K,K'$ for the two intersection complexes. Since
$[E_x\pi:\pi']>0$ and the simple bases pair diagonally, $[K]$
has nonzero coefficient in $[Rp_*q^*K']$. Hence $K$ occurs as a
constituent of some perverse cohomology sheaf. To see that a shift
of $K$ is a direct summand of the complex, forget equivariance,
an exact operation on perverse sheaves. Our local systems have
finite monodromy. Replacing the orbit stabilizer by its identity
component gives a finite cover on which they become constant.
They are summands of the direct image of the constant sheaf,
so their middle extensions are of geometric origin. Smooth
pullback by $q$ preserves middle extensions up to shift. The
decomposition theorem for $p$
\cite[Definitions~3.1.13--3.1.14 and Theorem~3.1.15]{dCM}
therefore gives the asserted direct summand.

Thus $\mathcal S_\pi$ lies in the singular support of $Rp_*q^*K'$.
The projections are smooth, hence noncharacteristic. By the
bounds for proper direct image and pullback \cite[Theorem~1.5(i)--(ii)]{GKS}, every covector $\xi$
in $\mathcal S_\pi$ admits a common refinement and a covector
$\xi'$ in $\mathcal S_{\pi'}$ with $(dp)^*\xi=(dq)^*\xi'$ there.
Properness of $p$ ensures that this also holds at limit points.
Evaluating on infinitesimal changes of basis gives the same moment
map value in $\mathfrak{gl}_N^*$ on the two flags. Under the trace
pairing this means that the endomorphism $Z$ is unchanged.

Choose a path of simple constituents for $r_\pi(x)$ successive
nonzero translations. At its end the step at $x$ must still contain
$Z\mathcal F_{\geqslant x-1}$, but its dimension modulo
$\mathcal F_{\geqslant x+1}$ is only $h_\pi(x)-r_\pi(x)$.
This proves \eqref{eq:rank}.
\end{proof}

\subsection{Ranks across one and two steps of a flag}
On the orbit of an associated parameter of good parity, choose
a basis for each block in decreasing order, with the antidiagonal
matrix for its form. Let $Z$ send each basis vector to the preceding
one, and the first to zero. This endomorphism is self-adjoint and
strictly lowers the flag. It gives a conormal vector to the orbit,
hence a point of $\mathcal S_\pi$. In particular, every block
containing $x,x-1$ contributes one to the rank in \eqref{eq:rank}.
Every block containing $x+1,x,x-1$ contributes one to the rank
of the composite at $x+1$.

For the remaining coordinates, use the induction in \eqref{eq:bad}.
The parabolic filtration of $D$ gives a filtration of $D\otimes\pi$
by the tensor identity. Each subquotient
uses the dual defining representation on the unitary factor, or
the dual defining or conjugate defining representation on a general
linear factor. Projection to a generalized infinitesimal character
is exact. The old and new multisets determine which coordinate was
lowered. A real block of bad parity lies on the translate
$\Lambda_N+1/2$ and a nonreal block has no real coordinate.
Neither meets $\Lambda_N$.

For a determinant character the two general linear choices correspond
to the strings centered at $y$ and $\bar y$ of its two blocks.
On the first string tensoring subtracts one at the last coordinate
of the highest weight. On the other string it adds one at the first
coordinate before reversal and negation. In the unitary group
coordinates each operation lowers the bottom of its own string.
A string can therefore contribute to an iteration of $E_x$ at
most once, and only if it ends at $x$. Once its bottom has moved
from $x$ to $x-1$, that string contains no $x$. This reasoning
applies separately to the two strings even if they coincide.
Combining the resulting bound for $r_{J_A}(x)$ with
\eqref{eq:rank} gives, on every lattice,
\begin{equation}\label{eq:cross}
 d_{J_A}(x)\geqslant
 \#\{\text{blocks in }A\text{ containing both }x\text{ and }x-1\}.
\end{equation}

To pass to arbitrary odd codimension we will use three observations.
For a nonzero finite-length module with a single generalized
infinitesimal character, we use the same definitions of $h,r,d$
as for a simple module.

\smallskip
\noindent\emph{Induction away from $x+\mathbb Z$.}
Let $I(\tau)$ be induction from a unitary group with additional
general linear factors whose coordinates in the larger group
avoid $x+\mathbb Z$. The tensor filtration leaves only one term
after projection, giving
\[
 E_x^j I(\tau)\cong I(E_x^j\tau),\qquad
 F_x^j I(\tau)\cong I(F_x^j\tau) \qquad (j\geqslant0).
\]
Induction preserves nonzero modules, so both maximal lengths
are unchanged. Since $h(x)$ is also unchanged, so is $d(x)$.

\smallskip
\noindent\emph{Passage to a subquotient.}
For a simple subquotient $\zeta$ of $I(\tau)$ with $\tau$ simple,
exactness of translation gives
\[
 r_\zeta(x)\leqslant r_\tau(x),\qquad
 h_\zeta(x)=h_\tau(x),\qquad d_\zeta(x)\geqslant d_\tau(x).
\]
Here the equality follows from the infinitesimal character of
the induction.

\smallskip
\noindent\emph{Change of codimension.}
For an associated pair, Lemma~\ref{lem:enlarge} allows us to add
spherical characters $\nu^{it}$ with $t$ avoiding $\pm\operatorname{Im}x$,
the old imaginary parts and their negatives. Lemma~\ref{lem:bad}
gives irreducible inductions, so \eqref{eq:mid} holds in any odd codimension by the
first observation. For Corollary~\ref{cor:period-equivalence}, assume that
both simple endpoints and the opposite representation belong to
associated packets. Choose the same auxiliary characters for the
two periods by Lemma~\ref{lem:enlarge}. The induction of the
original socle is irreducible by Lemma~\ref{lem:bad} and embeds
by exactness in the enlarged translation. It is therefore its
simple socle, so the corollary applies in this case as well.

\begin{proposition}\label{prop:two}
Let $\pi,\sigma$ be a distinguished pair in associated packets,
and write $\pi_g$ for the good-parity factor in \eqref{eq:bad}.
For $x\in\Lambda_{\dim A}$ we have
\begin{equation}\label{eq:two}
                  R_2(\pi_g,x+1)\leqslant d_{\sigma^\vee}(x+1/2).
\end{equation}
\end{proposition}

\begin{proof}
First take adjacent dimensions with $\pi$ on the larger group
and $\pi=\pi_g$. Fix a point $(\mathcal F,Z)\in\mathcal S_\pi$
and put
\[
 L=\mathcal F_{\geqslant x+2},\quad P=\mathcal F_{\geqslant x+1},
 \quad U=\mathcal F_{\geqslant x},\quad D'=\mathcal F_{\geqslant x-1}.
\]
The rank in question is $b=\dim((Z^2D'+L)/L)$, since $Z^2U\subset L$.
Suppose $b>d_{\sigma^\vee}(x+1/2)$. We have
\[
                  d_\pi(x+1)\geqslant R_1(\pi,x+1)\geqslant b .
\]
The last lower bound in \eqref{eq:row} now gives a period on
$E_x\pi$. Some simple constituent carries a period. Indeed, in
a composition series the first nonzero restriction descends to the
corresponding simple quotient. Lemma~\ref{lem:transfer} replaces
$U$ by a hyperplane and preserves $Z,L,P,D'$, so the rank $b$
is unchanged. We could repeat this indefinitely, whereas
$0<b\leqslant\dim(U/P)$ and the right side decreases at every step.

In general, enlarge the spaces to adjacent dimensions in this
order. The extra factors, including the spherical characters,
have no coordinates in $\Lambda_{\dim A}$ on the first side or
in $\Lambda_{\dim B}$ on the second. The opposite value of $d$
is unchanged. On the first side, induce a composition series of
$E_x\pi_g$ with the same extra factors. By exactness and the first
observation, the simple representation carrying the period is a
subquotient of $I(\tau)$ for some simple constituent $\tau$ of $E_x\pi_g$.
By the second observation its value of $d$ at $x+1$ is at least
$d_\tau(x+1)$. Lemma~\ref{lem:transfer} preserves the rank $b$,
so $d_\tau(x+1)\geqslant b$. Repeat with $\tau$ in place of
$\pi_g$. This does not require $\tau$ to be of Arthur type.
The same contradiction proves
\eqref{eq:two}.
\end{proof}

\section{Symmetric matrices and adjacent weights}\label{sec:slices}

The largest rank in \eqref{eq:rank} need not occur over the orbit
of $\pi$. It can occur over a smaller orbit in its closure.
When all exchanges join the same two adjacent levels, we compute
$d_\pi(x)$ by studying the characteristic cycle on a transverse
slice. The stalk Euler characteristics on this slice will also
determine the constituents of a kernel in Section~\ref{sec:quotient}.

\subsection{A transverse slice to an orthogonal orbit}
We work on the lattice $\Lambda_N$ of Section~\ref{sec:orbits}. Number
the levels from the top down, keeping empty levels so that a step
always has size one. Write $\mathcal F_i$ for the prefix through
level $i$. A pair of exchanged entries will be called \emph{adjacent}
if its levels are $i,i+1$. At a level $i$ of weight $y$, the
sign $\theta_i$ below is the component-group label $\eta_y$ of
Lemma~\ref{lem:labels} for the orbit in question. A fixed entry at
this level has Hermitian sign $(-1)^{j-1}\theta_i$ if it is the
$j$-th entry in the ordered list of all fixed entries.

\begin{lemma}\label{lem:slice}
Suppose that all exchanged pairs span at most two steps. Let $n_i$
be the number of adjacent pairs starting at $i$ and $g_i$ the number
going from $i$ to $i+2$. In the union of strata with all $g_i$
unchanged and no longer pairs, a transverse slice at the given orbit
is the product of the symmetric matrix spaces
$\operatorname{Sym}_{n_i}(\mathbb C)$ with coordinates $Z_i$.
On the stratum of ranks $r_i$ the new adjacent counts are $n_i-r_i$.
A local system with signs $\theta_i$ on the new fixed spaces restricts
on each positive-rank stratum to the character
$\delta_i=\theta_i\theta_{i+1}$ of the orthogonal factor at rank $r_i$.
On the old fixed spaces it retains the signs $\theta_i$.
\end{lemma}

\begin{proof}
Let $S$ be the symmetric permutation matrix, $p$ its involution
and $l(a)$ the level of an entry. The annihilator of the tangent
space $A^tS+SA$, for $A$ block upper triangular, consists of
symmetric matrices $B$ for which $BS$ is strictly block upper
triangular. The free symmetric entries are therefore precisely
those with
\begin{equation}\label{eq:slice}
                 l(a)<l(p(b)),\qquad l(b)<l(p(a)).
\end{equation}
Varying $S$ in these positions gives a space of variations in
perfect duality with the annihilator. The action map from the
product of the parabolic and this affine slice to the space of
symmetric forms is therefore smooth at the base point.

Call the earlier entry of an exchanged pair its \emph{start}. By
\eqref{eq:slice} a free entry joins two starts on one level, or a
start at $i$ paired to $i+2$ with a start or fixed entry at $i+1$.
The rows of the later entries of pairs never change. On the strata
under consideration the dimension of
$\mathcal F_i\cap\mathcal F_{i+1}^\perp$ is $g_i$. For a vector in
this intersection, testing against the later entries through $i+1$
kills all start coefficients except the $g_i$ going from $i$ to
$i+2$. Testing against the fixed entries through $i$ and the starts of
pairs completed by $i$ then kills all remaining coefficients other than
these $g_i$. Indeed none of those test entries can vary against one
of the $g_i$ starts by \eqref{eq:slice}. The dimension condition
forces the entire span of these starts to be orthogonal to
$\mathcal F_{i+1}$. Applying this at each $i$ kills every variation
involving a pair spanning two steps.

The remaining variations replace the forms on the adjacent pairs by
\[
                      \begin{pmatrix} Z_i&I\\ I&0\end{pmatrix}.
\]
By changes of basis $g,g^{-t}$ we can diagonalize $Z_i$ with $r_i$
ones and the other entries zero. An upper triangular congruence
splits off $r_i$ new fixed entries at each end. Conversely these
matrices realize all the stated ranks. The old orthogonal factors
act trivially on the slice, and the orthogonal group of the rank
$r_i$ part acts with the same determinant at both ends. This gives
the asserted local systems.
\end{proof}

\subsection{Conormal multiplicities and stalk Euler characteristics}\label{subsec:symmetric}
Let $b$ be the matrix size and $r$ the rank on the open stratum
of the support. Put $k=b-r$. For $\delta=1$ and $-1$ take the
middle extensions of the trivial and determinant local systems,
respectively. At $r=0$ use the same point sheaf for both signs.

For $r>0$ the characteristic cycle has the conormal to rank $r$
with multiplicity one. The only possible further component is the
conormal to rank $r-1$, by Raicu's theorem on symmetric matrices
\cite[pp.~1938--1939, especially Remark~1.5]{Raicu}. Its multiplicity is
\begin{equation}\label{eq:conormal}
                       \mathbf 1_{\{\delta=(-1)^{k+1}\}} .
\end{equation}
To see the sign and multiplicity directly, at rank $r-1$ eliminate
the nonsingular minor. The slice is the cone of symmetric matrices
of size $k+1$ and rank at most one. The finite map $v\mapsto vv^t$
from $\mathbb C^{k+1}$ is small, and the two summands of its shifted
direct image are the two middle extensions, distinguished by
$v\mapsto-v$. A general linear function pulls back to a nondegenerate
quadratic form. Its reduced Milnor cohomology is the top reduced
cohomology of the real sphere $S^k$, on which the antipodal map acts
by $(-1)^{k+1}$. Vanishing cycles commute with finite direct image,
giving \eqref{eq:conormal}.

Write $F_\delta(b,k)$ for the Euler characteristic of the stalk at
zero with the open-stratum shift removed. It vanishes for $k<0$
or $k>b$. In the range $0\leqslant k\leqslant b$ it is given by
\begin{equation}\label{eq:euler}
\begin{aligned}
 F_+(b,k)&=\binom{\lfloor b/2\rfloor+
     \mathbf 1_{\{b\ \mathrm{odd},\ r\ \mathrm{even}\}}}{\lfloor r/2\rfloor},
 &F_-(b,k)&=
 \begin{cases}
  \binom{\lfloor b/2\rfloor}{r/2}&\text{if $r$ is even},\\
  0&\text{if $r$ is odd}.
 \end{cases}
\end{aligned}
\end{equation}
L{\H o}rincz and Raicu \cite[Corollary~5.3]{LR} compute $F_+$ and
the local Euler obstruction $e_{0,j}$ of the rank $\leqslant j$ locus
at zero. The latter vanishes for $b$ even and $j$ odd and otherwise
equals $\binom{\lfloor b/2\rfloor}{\lfloor j/2\rfloor}$.
For $r>0$, the local index formula \cite[p.~3, (1.2)]{LR} applied
to \eqref{eq:conormal} with $\delta=-1$ gives
\[
             F_-(b,k)=e_{0,r}
                +\mathbf 1_{\{k\ \mathrm{even}\}}(-1)^{k+1}e_{0,r-1},
\]
since the two strata differ in dimension by $k+1$. Substitution
gives \eqref{eq:euler}.

\subsection{The correction term for two adjacent weights}
\begin{proposition}\label{prop:adjacent-weights}
Suppose the only exchanged entries are $n$ pairs between $x,x-1$.
Let $p,q$ be the respective numbers of fixed entries at these
two levels. Then
\begin{equation}\label{eq:adjacent-correction}
 d_\pi(x)=n+
  \mathbf 1_{\{pq>0,\ \eta_x\eta_{x-1}=(-1)^{n+1}\}} .
\end{equation}
The second term is zero if either label is absent.
\end{proposition}

\begin{proof}
The $n$ pairs give $d_\pi(x)\geqslant n$ by \eqref{eq:rank}.
If $pq>0$, join a fixed entry at $x$ to one at $x-1$. The resulting
orbit lies in the closure of the original one. A transverse slice
to this orbit in that closure is the cone of symmetric matrices
of size $n+1$ and rank at most one by Lemma~\ref{lem:slice}.
For the sign in \eqref{eq:adjacent-correction}, formula \eqref{eq:conormal} puts
the conormal of the smaller orbit in the singular support. The shift
along the $n+1$ pairs has rank $n+1$ there. This proves the lower bound.

To prove equality, fix the outside levels and the sum
$H=h_\pi(x)+h_\pi(x-1)>0$ while varying the two multiplicities.
Allow all outside labels and count over all pure inner forms.
This family contains every simple constituent of either translation.
Indeed, all prefixes except the variable one are nondegenerate. Degeneracy
of any shared prefix is a closed condition on both flags. By the
adjoint correspondence a sheaf supported on that condition cannot
contribute to the original orbit. Nondegeneracy of all shared
prefixes leaves only pairs between the two levels.

Omit the common factor for the outside signs and put
$s=\min(h_\pi(x),h_\pi(x-1))$. There are four label choices for
each $n<s$, and two for $n=s$ unless $2s=H$, when there is one.
The total is $4s+2$ or $4s+1$, respectively.
By Proposition~\ref{prop:string}, taking simple socles partitions
the family into strings on which $d$ is constant and the first
multiplicity runs from $d$ to $H-d$. Successive differences of the
counts give two strings at $d=0$, four at each $0<d<H/2$, and
three at $d=H/2$ if $H$ is even. For fixed $s$ the proposed lower
bounds have exactly this distribution through $d=s$. Of the four
sign choices for each $n<s$, two give $n$ and two give $n+1$.
The lower bounds thus have the same sum as the actual values, so
each is an equality. If $H=0$, both sides vanish.
\end{proof}

\section{Necessity of the matching criterion}\label{sec:necessity}

Assume $d(A,B)>0$. Proposition~\ref{prop:long} gives the first
inequality of Proposition~\ref{prop:test}. For the second
condition we isolate one center at a time. The last inequality
requires us to keep all centers with a defect at once. Either side may
be taken first, with the simultaneous change of centers described
in Section~\ref{sec:periods}.

\subsection{Reduction to a single center}
Shorten longest blocks to leave lengths at most three in $X$ and
at most two in $Y$. For a fixed $x$ put
\[
              m=X_3(x)>0,\qquad f=X_1(x),\qquad n=Y_2(x).
\]
Shortening preserves these three counts. Retain the length-three
blocks at $x$ and their mates in bad parity. Shorten all other
length-three blocks to singletons. To remove a length-two block
of $X$, move its positive character past those of exponent one
by \eqref{eq:commute}. The largest opposite exponent is at most
$1/2$, so the intermediate quotient argument following
Lemma~\ref{lem:line} applies. In this way we can remove all the
length-two blocks of $X$.

On the second side remove all length-two blocks except those at the
retained centers. Indeed, for an unwanted character of exponent
$1/2$ the closed-orbit exponent in Lemma~\ref{lem:line} is $1+k/2$.
A positive degree $k$ is impossible. Degree zero would require
the conjugate character at exponent one on the first side, which
is excluded because the retained centers are closed under
$x\mapsto\bar x$. The argument works for any such set of retained
centers, even if length-two blocks remain on the first side.
At each step the actual quotients still admit a period.

\subsection{Vanishing of the defect in bad parity}
Suppose $[x,3]$ has bad parity. Use Lemma~\ref{lem:bad} to write
the length-three and length-two pairs as determinant inductions
on their respective sides. We can work in consecutive dimensions,
with the first group larger, by Lemma~\ref{lem:enlarge}. Let
$\pi,\sigma$ be the resulting pair and $\omega=\sigma^\vee$. Then
\[
                             d_\omega(x+1/2)=n .
\]
Indeed, \eqref{eq:cross} gives the lower bound. All other occurrences
of $x+1/2$ on its lattice come from singletons of bad parity.
We can lower each of them once in the tensor filtration. The
successive choices yield a nonzero induced subquotient by exact
projection. If two coordinates of the same general linear factor
coincide, the two actions are on its two complex Lie algebra
factors and can be used in succession.

Suppose $m>n$. In the tensor filtrations for every $E_x^j\pi$ the
determinant factors of length three containing $x$ in the middle
are unchanged. Neither $x$ nor $x+1$ is the bottom of such a
string. Thus for every simple constituent $\tau$ we have
$d_\tau(x+1)\geqslant m$. In fact further applications of $E_{x+1}$
can move at most $h_\tau(x+1)-m$ entries on each filtered piece,
and exactness gives the same bound on its subquotients.
Since $m>n=d_\omega(x+1/2)$, \eqref{eq:row} lets us choose a simple
constituent of each successive $E_x^j\pi$ with a period against
$\sigma$. This contradicts the finite multiplicity of $x$.
Hence $m\leqslant n$.

\subsection{The defect bound in good parity}
Suppose $[x,3]$ has good parity. Take the pair $\pi,\sigma$ obtained by
the reduction at $x$. Put $p=Y_1(x+1/2)$ and $q=Y_1(x-1/2)$.
The two-step shift along the length-three blocks has rank at least $m$.
Propositions~\ref{prop:two} and~\ref{prop:adjacent-weights}, in the form
\eqref{eq:two} and \eqref{eq:adjacent-correction}, now give
\begin{equation}\label{eq:defect-bound}
           m\leqslant n+
             \mathbf 1_{\{pq>0,\ f\equiv n+1\pmod{2}\}} .
\end{equation}
To see the sign, use \eqref{eq:dual} to write
$d_{\sigma^\vee}(x+1/2)=d_\sigma(1/2-x)$. If $pq>0$, the labels
in \eqref{eq:adjacent-correction} are those of $\sigma$ at $1/2-x$ and $-1/2-x$.
Their product is $(-1)^f$ by \eqref{eq:adjacent}. If $pq=0$ there
is no extra term. The tensor filtration shows that the bad-parity
singletons do not affect this calculation.

Suppose $m>n$. Then \eqref{eq:defect-bound} gives $m=n+1$ and
$f\equiv m\pmod2$. Since $f\geqslant m$, it remains to exclude
$f\geqslant m+2$. In that case remove two copies of $\chi_x$ from
the first core, keeping its labels, and denote the resulting
tempered representation by $T_0$. Since $f-2\geqslant1$,
Ichino's description of tempered induction
\cite[\S\S5.3.1--5.3.2]{Ichino} identifies the original core
representation with $\chi_x\rtimes T_0$. Thus the first standard module
has a quotient
\[
 (\chi_x\nu)^{\times m}\times\chi_x\rtimes T_0
 \ \twoheadrightarrow\
 (\chi_x\nu)^{\times(m-1)}\times
                      D_2(\chi_x\nu^{1/2})\rtimes T_0 .
\]
The last two characters give the determinant quotient. We can
move it to the front by \eqref{eq:commute}. Let $\pi_0$ be the
Langlands quotient formed from the remaining $m-1$ characters
and $T_0$. By uniqueness of the simple quotient,
\[
                    D_2(\chi_x\nu^{1/2})\rtimes\pi_0
                                      \twoheadrightarrow\pi .
\]

Enlarge to consecutive dimensions with the first space larger,
placing the auxiliary spherical characters in the cores. Pull back
on the second side to the standard module. Lemma~\ref{lem:plane}
with $u=1/2$ forces $n\geqslant1$, ruling out $n=0$ at once.
It leaves a period on $\pi_0$ against the second standard module
with one positive character removed.

Choose a simple constituent on the second side that carries a
period. It has $n'\leqslant n-1$ length-two blocks at the original
comparison center. All its other blocks are singletons. Indeed,
with only adjacent pairs the slice of Lemma~\ref{lem:slice} is the
entire transverse slice. By \eqref{eq:stalk} the orbit of the
standard module lies in the closure of the orbit of the constituent.
The latter orbit must meet this slice, where positive rank can
only decrease the number of adjacent pairs.
Bad-parity singletons can be moved to the outside before taking
constituents and restored by Lemma~\ref{lem:bad}.

The new pair thus satisfies \eqref{eq:defect-bound} with $m-1,f-2,n'$
in place of $m,f,n$. It follows that
\[
                   n=m-1\leqslant n'+1\leqslant n .
\]
Equality forces $n'=n-1$ and $f-2\equiv n\pmod2$, contrary to
$f\equiv n+1\pmod2$. This proves that any defect is one and that
there is no singleton at its center on the same side.

\subsection{The joint bound on neighboring singletons}
Return to the pair obtained by shortening to lengths at most
three in $X$ and at most two in $Y$. This time retain all
length-two blocks in $X$, and retain the length-three blocks at
every center $y$ with $e_X(y)=1$. In $Y$ keep only the length-two
blocks at these centers. The removals were justified above.
Apply \eqref{eq:cross} and \eqref{eq:mid} at $x+1/2$. Counting
the blocks that contain both $x+1/2,x-1/2$ gives
\[
 X_2(x)+\sum_{\substack{y=x\pm1/2\\e_X(y)=1}}X_3(y)
 \ \leqslant\
 Y_1(x)+\sum_{\substack{y=x\pm1/2\\e_X(y)=1}}Y_2(y).
\]
Each difference $X_3(y)-Y_2(y)$ in the two sums is one.
This gives \eqref{eq:capacity} even when two neighboring centers
require singletons at the same weight. Exchanging the two sides
completes the proof of necessity.

\section{Descent to the Langlands quotients}\label{sec:quotient}

For the distinguished tempered cores, \eqref{eq:standard} gives
a single line of periods on the corresponding standard modules.
A period descends to the Langlands quotients precisely when it
vanishes on the kernel of each quotient map. Since the line is unique, we may use
different smaller pairs to prove vanishing on the two kernels.

For example, shortening the shorter of two matched blocks may
leave the longer one without a partner. We can shorten the longer
block alone for one assertion and both blocks for the other.

\subsection{Two factorizations of a period}
Let $M,N$ be the specified standard modules with quotients
$\pi,\sigma$. Suppose we have
\[
       M\twoheadrightarrow P\twoheadrightarrow\pi,\qquad
       N\twoheadrightarrow Q\twoheadrightarrow\sigma .
\]
Then
\begin{equation}\label{eq:both}
       m(P,\sigma)>0,\quad m(\pi,Q)>0
                  \quad\Longrightarrow\quad m(\pi,\sigma)>0 .
\end{equation}
Indeed, pull the two periods back to $M,N$. The first vanishes on
$M\times\ker(N\to\sigma)$ and the second on
$\ker(M\to\pi)\times N$. By \eqref{eq:standard} the two pullbacks
span the same line. Each therefore vanishes on both kernels and
descends to $\pi,\sigma$. The resulting bilinear form is continuous
because surjections of Fr\'echet spaces are open. This is the
descent argument of Chen, Chong and Wang \cite[Lemma~7.4]{CCW},
applied here directly to real groups.

Choose a block $[x,j]$ of maximal length $j\geqslant2$ in
$A$. If it has good parity, set $a=1$ and $\tau=\chi_x$. If it
has bad parity, take its mate as well and set $a=2$ and
$\tau=\chi_x\times\chi_{\bar x}$. Write $s=(j-1)/2$, and let
$\pi^-$ be the specified quotient after shortening. The cores
are unchanged. Exact induction and the unique simple quotient
property give
\begin{equation}\label{eq:middle}
 M\twoheadrightarrow P=\tau\nu^s\rtimes\pi^-
       \twoheadrightarrow\pi,\qquad
                \pi\hookrightarrow
                          \tau\nu^{-s}\rtimes\pi^- .
\end{equation}
For the embedding, apply the quotient construction to the
contragredient. Its outer factor is $\tau^\vee\nu^s$, since
$\tau$ is conjugate self-dual. Dualizing gives the indicated
negative exponent. Here a twist of a general linear representation uses
the determinant. The same argument works whenever the chosen
factors can be put first by invertible intertwiners.

To apply \eqref{eq:both}, we can sometimes shorten each
side separately. Let $\sigma^-,Q$ be the analogues of $\pi^-,P$
for the second group. By \eqref{eq:lift}, a period on $\pi^-,\sigma$
gives one on $P,\sigma$, while a period on $\pi,\sigma^-$ gives
one on $\pi,Q$.

\subsection{A period from the closed orbit}
For blocks of consecutive lengths, induction may give us only the
periods obtained by shortening the longer block alone and by
shortening both blocks.
The embedding in \eqref{eq:middle} then recovers the
second period in \eqref{eq:both}. The half step between the
exponents comes from restriction to a closed orbit.

\begin{lemma}\label{lem:closed}
Suppose $\dim V=N_0=\dim W+1$ and $W$ contains an isotropic
$a$-plane. Let $\sigma^-$ be irreducible on the group obtained
from $W$ by removing $a$ hyperbolic planes. With \eqref{eq:middle},
\[
             m(\pi^-,\sigma^-)>0
           \quad\Longrightarrow\quad
             m(\pi,\tau^\vee\nu^{s-1/2}\rtimes\sigma^-)>0 .
\]
\end{lemma}

\begin{proof}
In the embedding of \eqref{eq:middle}, restrict sections to the
closed variety of isotropic $a$-planes in $W$. The two
half moduli have exponents $(N_0-a)/2$ and $(N_0-1-a)/2$.
The real twists sum to $-1/2$, so contraction by the natural
pairing of $\tau,\tau^\vee$ and the smaller period produces a
density on that variety. Its integral is an invariant bilinear form.

Evaluation at a base plane is nonzero on the embedded $\pi$.
Otherwise every translate of every section would vanish there,
forcing all sections to vanish identically. The image is stable
under the Levi and hence dense in the irreducible fiber.
The contraction is a nonzero continuous bilinear form on the
two fibers. Thus some section of $\pi$ pairs nontrivially at
the base plane with a vector in the second fiber. Extend that
vector locally and multiply by a test function supported in a
sufficiently small chart to obtain a nonzero integral.
\end{proof}

To apply the lemma, suppose the chosen lengths are $j,j-1$ with
$j\geqslant3$ and the centers agree in the comparison coordinates.
Given periods on $\pi^-,\sigma$ and $\pi^-,\sigma^-$, use
Lemma~\ref{lem:enlarge} to make the first space one dimension
larger. Then \eqref{eq:lift} gives the first hypothesis of
\eqref{eq:both}, and Lemma~\ref{lem:closed} gives the second since
$Q=\tau^\vee\nu^{s-1/2}\rtimes\sigma^-$. Each positive character
removed from the second standard module supplies one of the
required hyperbolic planes. In bad parity both members of the
pair are shortened together. In this case the inducing data
on the second side have unitary part
$\chi_{-x}\times\chi_{-\bar x}\cong\tau^\vee$, including when
$x$ is real and the characters coincide. The same spherical
characters can be used before and after shortening.

\subsection{Determinant characters and induction at exponent zero}
A pair of bad-parity blocks of length two gives a determinant
character of $\mathrm{GL}_2(\mathbb C)$, which has no Whittaker
model. We cannot apply \eqref{eq:lift} to it. A different issue
arises at exponent zero, where induction by a good-parity character
may have several summands. We need to identify them all.

\begin{lemma}\label{lem:badrestore}
Suppose we remove a bad-parity pair $[x,2]+[\bar x,2]$ from
$X$ and the two matching singletons $[x,1]+[\bar x,1]$ from
$Y$. If the remaining associated packets admit a period, so do
the original packets.
\end{lemma}

\begin{proof}
Set $\chi=\chi_x$. By Lemma~\ref{lem:enlarge} we can arrange
that the original spaces have dimensions $N_0,N_0-1$. After
removal the dimensions are $N_0-4,N_0-3$, so the second space
is now larger. Choose a distinguished pair $\pi_0,\sigma_0$
for these smaller spaces. By Lemma~\ref{lem:bad} we must restore
\[
           \pi=D_2(\chi)\rtimes\pi_0,\qquad
           \sigma=\chi^{-1}\rtimes\sigma_0 .
\]
We construct the period by restricting sections to planes
containing a given line.

Fix an isotropic line $D_0$ in $W$ and put
$V'=D_0^{\perp_V}/D_0$, $W_0=D_0^{\perp_W}/D_0$.
The isotropic planes in $V$ containing $D_0$ form a closed
submanifold identified with the isotropic lines in $V'$. Restriction
of sections of $\pi$ gives a surjection onto
\[
                     I'=\chi\nu^{1/2}\rtimes\pi_0
\]
on $\mathrm U(V')$, with the additional factor
$\chi\nu^{(N_0-2)/2}$ on $D_0$. Indeed the plane and line half
moduli have exponents $(N_0-2)/2$ and $(N_0-3)/2$. The radical
of the line parabolic acts with determinant one on the plane and
trivially on its orthogonal quotient. Surjectivity follows by
extending smooth sections using local normal projections and a
partition of unity.

By \eqref{eq:lift} there is a period on $I',\sigma_0$. Translate
the restriction map over the line variety of $W$ and pair with
sections of $\sigma$. The unitary characters on the line cancel,
and the two half moduli give the density. The integral is nonzero
by surjectivity and the local test in Lemma~\ref{lem:closed}.
\end{proof}

\begin{lemma}\label{lem:zero}
Suppose $A$ has lengths at most three and contains no $[v,3]$.
Let $[v,1]$ have good parity. Then $\chi_v\rtimes J_A$ is the
direct sum of the quotients for $A+2[v,1]$ whose core labels
extend the given ones, each once.
\end{lemma}

\begin{proof}
Since $[v,3]$ is absent, \eqref{eq:commute} allows us to move
$\chi_v$ past every positive character in $M_A$. By Ichino's
description of tempered induction \cite[\S\S5.3.1--5.3.2]{Ichino},
inducing $\chi_v$ into the core gives the sum over all extensions.
Thus $\chi_v\rtimes J_A$ is a quotient of the corresponding sum of
standard modules. It is unitary by Lemma~\ref{lem:bad} and hence
semisimple, so only the listed simple quotients can occur.
To see that each occurs once, expand $[J_A]$ in standard modules.
Induction at exponent zero preserves the norm of Lemma~\ref{lem:bad}.
The induced leading term contains each of the listed quotients
once, and terms of smaller norm cannot cancel them.
\end{proof}

\subsection{The kernel after adding an adjacent pair}
A precise calculation of the possible kernel is needed when every
matching singleton at a center is already in use. Let the parameter
have good parity and lengths at most two. In the notation of
Lemma~\ref{lem:slice}, write $\mathbf n=(n_i)$ for its adjacent
counts, $h_i$ for the level sizes and $f_i=h_i-n_{i-1}-n_i$ for
the fixed dimensions. Write $M(\mathbf n,\eta)$ and
$J(\mathbf n,\eta)$ for the standard module and quotient.
A sign $\eta_i$ is present only for $f_i>0$.

Suppose we add a pair at a position already occupied by $n$ pairs.
The resulting induction maps onto the desired quotient. To show
that a period descends, we will compare two signs. When the opposite
core has exactly $n+1$ matching characters, \eqref{eq:adjacent}
requires the product of the endpoint labels, if both are present,
to be $(-1)^{n+1}$. The next proposition gives the opposite product
for every constituent of the kernel.

\begin{proposition}\label{prop:add}
Let $v$ be the midpoint of levels $i,i+1$ and put $n=n_i$.
The Langlands quotient obtained by adding a pair at these
levels and preserving all fixed labels occurs once in
\[
                    \chi_v\nu^{1/2}\rtimes J(\mathbf n,\eta).
\]
Every other constituent retains the original counts $n_j$ for
$j\ne i$ and has fixed entries at both $i$ and $i+1$. Their
labels satisfy $\theta_i\theta_{i+1}=(-1)^n$.
\end{proposition}

\begin{proof}
Consider the quotient with adjacent counts $\mathbf k$, where
$0\leqslant k_j\leqslant n_j$, and fixed labels $\theta$.
Set $\delta_j=\theta_j\theta_{j+1}$. If a sign is absent, assign
it either value, since the corresponding rank is then zero. By Lemma~\ref{lem:slice} and \eqref{eq:stalk},
\begin{equation}\label{eq:matrix}
 [M(\mathbf n,\eta):J(\mathbf k,\theta)]
       =\mathbf 1_{\{\theta_j=\eta_j\ \mathrm{if}\ f_j>0\}}
                        \prod_j F_{\delta_j}(n_j,k_j).
\end{equation}
There are no other constituents, since the slice is the product
of the full symmetric matrix spaces. Smooth pullback identifies
the middle extension with the external product on this slice, with
the open-stratum shifts removed in \eqref{eq:stalk}. To check the
Kottwitz signs, insert the new fixed entries at the common boundary
of the two levels, replacing the same number of hyperbolic planes.
If the number inserted at each end is even, the alternating
Hermitian signs at that end give equal numbers of positive and
negative directions. For an odd number \eqref{eq:euler} requires
$\delta_j=1$, so the two unpaired signs cancel by
Lemma~\ref{lem:labels}. All later positions shift by an even number.
Thus the forms agree in every nonzero term.

Fix a final label $\theta$. Both \eqref{eq:matrix} and its inverse can only
enlarge the fixed spaces. On standard modules induction adds one
pair at $i$ without changing these spaces, since all positive
exponents are $1/2$. Each intermediate label is therefore the
restriction of $\theta$. All smaller counts are feasible. We may
thus invert, induce and expand using the matrices of Euler
characteristics $F_{\delta_j}$ separately. All factors except the
$i$-th cancel.

On that factor put $(SF)(n,k)=F(n+1,k)$. Let $e_k$ denote the
unit row of index $k\geqslant0$ and set $e_{-1}=0$.
Formula~\eqref{eq:euler} gives
\[
\begin{aligned}
 (F_+^{-1}SF_+)(n,\cdot)
   &=e_{n+1}+
      \begin{cases}
       e_0& n=0,\\
       e_{n-1}& n>0\text{ even},\\
       0& n\text{ odd},
      \end{cases}\\
 (F_-^{-1}SF_-)(n,\cdot)
   &= e_{n+1}+\mathbf 1_{\{n\ \mathrm{odd}\}}e_{n-1}.
\end{aligned}
\]
Indeed, after multiplication on the left by $F_\delta$, the
identity in column $k\geqslant1$ is Pascal's rule
\[
 F_\delta(n+1,k)=F_\delta(n,k-1)
             +\mathbf 1_{\{\delta=(-1)^{k+1}\}}F_\delta(n,k+1).
\]
Column zero gives $F_+(n,0)$ and $F_-(n,1)$, respectively.
Only the term $e_{n+1}$ retains all the old fixed dimensions.
Every other term has fixed entries at both ends and occurs only for
$\delta_i=(-1)^n$, as asserted.
\end{proof}

\section{Sufficiency of the matching criterion}\label{sec:restore}

For ordinary relevance the two factorizations of
Section~\ref{sec:quotient} suffice. To remove a defect, we replace a
block of length three by a block of length two and a singleton.
The tempered core stays fixed. We show that the specified quotients
before and after this replacement are consecutive members of a
translation string. Corollary~\ref{cor:period-equivalence} then transfers
the period back to the original quotient.

\subsection{Removing a defect by translation}
Suppose $\mathcal C(X,Y)$ holds and all blocks have good parity.
Assume that the largest length in $X$ is three and that every
center of a length-three block has defect one. Suppose also that
$Y$ has lengths at most two and that each of its length-two blocks
has the same center as a length-three block of $X$. The length-two
blocks of $X$ are unrestricted.

Let $c$ be the largest center of a length-three block in $X$. Put
\[
       u=c+1,\qquad \ell=c-1,\qquad a=c+1/2,\qquad b=c-1/2 .
\]
If $m=X_3(c)$, then $Y_2(c)=m-1$ and $X_1(c)=m$. The choice
of $c$ gives $Y_2(u)=0$. Write $r=X_2(a)$ and $p=Y_1(a)$.
By \eqref{eq:capacity} we have $p\geqslant r+1$.

First enlarge $X$ as follows. If there is no singleton at $u$,
add two copies of $[u,1]$. Then add $p-1-r$ copies of $[a,2]$.
Denote the result by $\widetilde X$ and put $R=p-1$. There is now
a fixed entry at $u$, and equality holds in \eqref{eq:capacity}
at $a$. The defects are unchanged. The specified representation
$\sigma$ on the second side is also unchanged, since the only
possible addition to the first core is a pair of identical
characters. At the midpoint $a$ we have
\begin{equation}\label{eq:full}
             h_{\sigma^\vee}(a)=p+m-1=m+R .
\end{equation}
Indeed, only the singletons at $a$ and the blocks $[c,2]$
contribute to this multiplicity in $Y$.

Now replace one $[c,3]$ in $\widetilde X$ by $[b,2]+[c,1]$,
and denote the result by $\widetilde X'$. The core is unchanged,
and the defect at $c$ disappears. At $b$ the new length-two block
uses the singleton previously required by this defect. At $a$ one
singleton becomes free. Thus $\mathcal C(\widetilde X',Y)$ holds
with one fewer defect.

\begin{proposition}\label{prop:end}
If the specified quotient for $\widetilde X'$ has a period against
$\sigma$, then the specified quotient for $X$ has a period against
$\sigma$.
\end{proposition}

\begin{proof}
Write $\pi,\pi'$ for the specified quotients for $\widetilde X$
and $\widetilde X'$, respectively, and put $D_0=m+R$. To show
that $d_\pi(u)=D_0$ and that $\pi'$ is the simple socle of $E_u\pi$,
we translate both representations in the reverse direction to a
common endpoint.

Put $s=X_2(b)$, $k=X_3(\ell)$ and $f=\widetilde X_1(u)>0$.
The table gives the multiplicities of the pairs and fixed entries
that enter the calculation. The replacement moves the upper end of a single
pair from $u$ to $c$.
\[
\begin{array}{@{}ccccccc@{}}
 \toprule
 & (u,\ell)&(c,\ell)&(c,\ell-1)&(u,c)&
       \text{fixed at }u&\text{fixed at }c\\
 \midrule
 \pi  &m&s&k&R&f&m\\
 \pi' &m-1&s+1&k&R&f&m\\
 \bottomrule
\end{array}
\]
All unlisted pairs and all fixed labels agree.

\smallskip
\noindent\emph{Lower bounds at the two starting points.}
For $\pi$, the $m$ blocks of length three at $c$ and the $R$
blocks of length two at $a$ give $d_\pi(u)\geqslant D_0$ by
\eqref{eq:cross}. For $\pi'$ this count gives only $D_0-1$.
To obtain the missing unit, join one fixed entry at $u$ to one
at $c$, forming an additional adjacent pair.

In a transverse slice at the new orbit, the support of the
intersection complex for $\pi'$ is the cone of matrices of rank
at most one in $\operatorname{Sym}_{R+1}(\mathbb C)$, with all
other transverse coordinates zero. Indeed, the two orbits have
the same counts $g_i$ of pairs spanning two steps. On the closure
of the original orbit the dimensions of
$\mathcal F_i\cap\mathcal F_{i+1}^\perp$ cannot drop. Near the new
orbit they cannot exceed their values there. The same argument
with $\mathcal F_{i+2}^\perp$ excludes longer pairs.
Lemma~\ref{lem:slice} now applies. Only the adjacent count between
$u$ and $c$ changes, and it changes by one.

By \eqref{eq:adjacent} the product of the two original fixed labels
is $(-1)^p=(-1)^{R+1}$. Formula~\eqref{eq:conormal} therefore puts
the conormal bundle of the new orbit in $\mathcal S_{\pi'}$.
There are still $m-1$ fixed entries at $c$, one for each of the
$m-1$ pairs from $u$ to $\ell$. The shift along these triples and
the $R+1$ adjacent pairs gives a self-adjoint conormal vector of
rank $D_0$ from level $c$ to level $u$. Thus
$d_{\pi'}(u)\geqslant D_0$ by \eqref{eq:rank}.

\smallskip
\noindent\emph{The common endpoint.}
In either starting flag put
\[
 P_0=\mathcal F_{\geqslant u+1},\qquad
 P=\mathcal F_{\geqslant u},\qquad Q=\mathcal F_{\geqslant c},
 \qquad L=Q\cap Q^\perp .
\]
In an adapted basis the radical $L$ is spanned by the starts in $Q$
paired below $c$. Since no length-three block has center above $c$,
we have $P_0\cap L=0$. Replacing $P$ by $P_*:=P+L$ moves to $u$
every start at $c$ paired below $c$. In either case we get $m+s$
pairs from $u$ to $\ell$ and $k$ pairs from $u$ to $\ell-1$,
with all other pairs and all fixed entries unchanged. The resulting
orbit and fixed labels are the same. They define a simple
representation $\pi_*$ on the same real form by Lemma~\ref{lem:labels}.

For \eqref{eq:first} we have $c=0$, $m=1$ and $R=s=k=0$.
The sole pair is $(1,-1)$ for $\pi$ and $(0,-1)$ for $\pi'$.
Its start spans $L$. Thus $P$ already contains $L$ for $\pi$,
while for $\pi'$ a single step moves the start from $0$ to $1$.
Both flags have fixed entries $1,1,0$, the first two added in the
enlargement. The root numbers of Section~\ref{sec:periods} give
labels $+1,-1$ at $1,0$, respectively. The Hermitian signs $+,-,-$
and one hyperbolic plane give signature $(2,3)$ in both cases.

In general put $n_0=\dim P_0$ and
$t=n_0+f+R+X_2(u+1/2)$. The last summand counts pairs ending
at $u$ from $u+1$. The table records the dimensions, with
$\dim L=m+s+k$ and $D_0=m+R$.
\[
\begin{array}{@{}c c c c c c c@{}}
\toprule
 \tau & P_0 & P & P\cap L & P_* & Q & P_*/P\\
\midrule
 \pi  & n_0 & t+m   & m   &t+\dim L&t+\dim L+D_0&s+k\\
 \pi' & n_0 & t+m-1 & m-1 &t+\dim L&t+\dim L+D_0&s+k+1\\
\bottomrule
\end{array}
\]
In particular $j=\dim(P_*/P)=h_\tau(c)-D_0$. We claim that
\begin{equation}\label{eq:factorial}
                          [F_u^j\tau:\pi_*]=j! .
\end{equation}
For $j=0$ we have $P=P_*$ and $\tau=\pi_*$. For $j>0$, iterate
the adjoint correspondence for $F_u$ in Lemma~\ref{lem:transfer}.
By proper base change the resulting correspondence records chains
\[
          P=P^{(0)}\subset P^{(1)}\subset\cdots
              \subset P^{(j)}=P_*,\qquad
              \dim P^{(i)}=\dim P+i ,
\]
with every other prefix fixed. We pull the intersection complex
of $\pi_*$ back from the final flags and push it forward to the
starting flags.

\smallskip
\noindent\emph{The dense starting orbit.}
Over a flag in the orbit of $\pi_*$ choose a general subspace $P$
of codimension $j$ in $P_*$ containing $P_0$. In $P_*/P_0$ the
image of $L$ has dimension $m+s+k\geqslant j$. Hence $P+L=P_*$
and $P\cap L$ is a general subspace of $L$ of dimension $m$
or $m-1$, respectively. It meets
$Q\cap\mathcal F_{\geqslant\ell}^{\perp}$ trivially, since the
latter space has dimension $k$ and $m+k\leqslant\dim L$.

The pairing of $P$ with each unchanged prefix through $Q$ has
the same rank as that of $P_*$ with that prefix, since $L\perp Q$.
The rank of the form on $P$ also stays the same. For each later
prefix $D\supsetneq Q$ we have $P\cap D^\perp=0$, since $D$
contains $\mathcal F_{\geqslant\ell}$ and
$P\cap L$ avoids $Q\cap\mathcal F_{\geqslant\ell}^\perp$.
Together with $\dim(P\cap L)$ these ranks recover the orbit of $\tau$.
Projection to the final flags is smooth with flag variety fibers.
Thus the above choices are dense over the support of the final
intersection complex. Projection to the starting flags is proper,
so the image of that support is the closure of the orbit of $\tau$.

\smallskip
\noindent\emph{Uniqueness of the final prefix.}
Fix a starting flag in this dense orbit. Any final prefix $P_*$
in the support must satisfy
$\dim(P_*\cap Q^\perp)\geqslant m+s+k$ by semicontinuity.
Since $P_*\subseteq Q$, this forces $L\subseteq P_*$. It also
contains $P$, so the dimensions in the table force $P_*=P+L$.
This choice lies in the orbit of $\pi_*$ itself.

\smallskip
\noindent\emph{The fiber and its local system.}
Only the intermediate prefixes remain free. By proper base change
the graded stalk is the fiber of the final local system tensored
with the cohomology of the complete flag variety of $P_*/P$, up
to the shift of the final intersection complex. The stabilizer of
the starting flag preserves $P+L$. Its action on flag cohomology
factors through the connected group $\mathrm{GL}(P_*/P)$ and is
trivial. In an adapted basis, reflection in any fixed entry represents
the same component at the endpoint, since the change of prefix
moves only starts of pairs. These reflections generate the
component group, so the character on the remaining factor is
precisely that of the local system of $\tau$.

On the dense orbit, no simple summand supported on the boundary
contributes to the stalk. The coefficient of the simple class for
$\tau$ is therefore, up to sign, the Euler characteristic of this
flag variety. Its cells are indexed by the permutations of $j$
letters, so this coefficient has absolute value $j!$. The simple
bases pair diagonally with entries of absolute value one. Adjointness
and nonnegativity of composition multiplicities give \eqref{eq:factorial}.

By Proposition~\ref{prop:string} the maximum number of reverse
steps from $\tau$ is $h_\tau(c)-d_\tau(u)$. Our lower bounds on
$d$ make this number at most $j$, while \eqref{eq:factorial} makes
it at least $j$. Thus $d_\pi(u)=d_{\pi'}(u)=D_0$. Both sequences of
simple socles end at $\pi_*$. The sequence from $\pi'$ has one
more step, so inverting the common steps gives $\pi$ as the simple
socle of $F_u\pi'$. Equivalently, $\pi'$ is the simple socle of
$E_u\pi$.

\smallskip
\noindent\emph{Transferring the period.}
We have $h_\pi(u)\geqslant D_0+f>D_0$. By \eqref{eq:full} the
opposite multiplicity is exactly $D_0$. Corollary~\ref{cor:period-equivalence}
therefore transfers the period from $\pi'$ to $\pi$. We use here
the extension to odd codimension in Section~\ref{sec:orbits},
which applies because both starting representations belong to
associated packets. No period on $\pi_*$ is needed, and we do not
assume that $\pi_*$ is of Arthur type.

Remove the added blocks $[a,2]$ one at a time. Their positive
characters can be put first by \eqref{eq:commute}, and
Lemma~\ref{lem:line} applies since $L(\sigma)\leqslant1/2$.
If we also added two copies of $[u,1]$, the quotient now obtained
is a summand of $\chi_u\rtimes J_X$ by Lemma~\ref{lem:zero},
since $X$ contains no $[u,3]$. This induction consequently has
a period. Apply the upper bound in Lemma~\ref{lem:line} at
exponent zero. Even when $L(\sigma)=1/2$, the requisite character
is absent because $Y_2(u)=0$. We obtain a period for $J_X$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main}}\label{subsec:proof}
It remains to prove existence under $\mathcal C(X,Y)$. We induct
lexicographically on
\[
 (\Delta,W,N):=\left(\sum_x(e_X(x)+e_Y(x)),\,
         \sum_{[x,j]\text{ in }X,Y}(j-1),\,
         \dim X+\dim Y\right),
\]
counting blocks with multiplicity. We put the total defect first
because removing a defect may require adding auxiliary blocks.
If all blocks are singletons, the tempered theorem applies.

Among the counts $X_i(y)$, shortening $[x,j]$ to $[x,j-2]$ changes
only $X_j(x)$ and preserves the core. In bad parity we always
shorten both members of a pair. The specified core labels are
unchanged by Proposition~\ref{prop:unique}. Whenever the proof
requires adjacent dimensions, we first apply induction to the
smaller parameters. We then use Lemma~\ref{lem:enlarge} with
the same auxiliary characters for all pairs involved in that
step. The equality in \eqref{eq:enlarge} returns the resulting
period to the original dimensions.

\smallskip
\noindent\emph{Shortening the longest blocks.}
Let $j,j'$ be the largest lengths in $X,Y$, with zero for the empty
parameter. Exchanging the two factors and dualizing both comparison
parameters if necessary, assume $j\geqslant j'$.

The third column gives the first strict decrease. In the first two
rows it is $W$ unless shortening a block of length three removes a
defect. The last three length-two cases concern a center $v$ with
$n=Y_2(v)>0$, $X_3(v)=0$ and $f=X_1(v)$.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llll@{}}
\toprule
Case & Reduction and count & Decrease & Restoration\\
\midrule
$j=j'\geqslant2$ & Lower $X_j$ or $Y_j$ separately
   & $W$ or $\Delta$ & \eqref{eq:lift}, \eqref{eq:both}\\
$j\geqslant4$, $j'<j$ & Lower $X_j$ alone or with $Y_{j-1}$
   & $W$ or $\Delta$ & \eqref{eq:lift}, Lemma~\ref{lem:closed}, \eqref{eq:both}\\
$j=3>j'$, $0<X_3\leqslant Y_2$ & Lower $X_3$ alone or with $Y_2$
   & $W$ & \eqref{eq:lift}, Lemma~\ref{lem:closed}, \eqref{eq:both}\\
\midrule
Bad parity, length two & Delete pair and partners in \eqref{eq:capacity}
   & $W$ & Lemma~\ref{lem:badrestore}\\
Bad parity, singletons & Delete a free pair
   & $N$ & \eqref{eq:lift}, Lemma~\ref{lem:bad}\\
\midrule
$X_2\not\equiv0$ & Shorten either length-two block
   & $W$ & \eqref{eq:lift}, \eqref{eq:both}\\
Otherwise, $f>n$ & Reduce $(f,n)$ to $(f-2,n-1)$
   & $W$ & Lemmas~\ref{lem:closed}, \ref{lem:zero}\\
Otherwise, $f=n$ & Reduce $n$ by one
   & $W$ & \eqref{eq:lift}, Proposition~\ref{prop:add}\\
\midrule
Remaining defect & Replace $[c,3]$ using \eqref{eq:capacity}
   & $\Delta$ & Proposition~\ref{prop:end}\\
\bottomrule
\end{tabular}
\end{center}

If $j=j'\geqslant2$, shorten a longest block on either side
separately. Both operations preserve the numerical test of
Proposition~\ref{prop:test}. No block of length $j+1$ on the
other side needs the block we shorten. For $j=3$ a defect at the chosen
center, if present, disappears, so the new singleton is allowed.
For $j=2$ there are no defects. Induction gives periods on the
two smaller pairs. Lifting each by \eqref{eq:lift} and applying
\eqref{eq:both} gives the required period.

If $j\geqslant4$ and $j'<j$, the inequality at index $j$ forces
$j'=j-1$ and supplies a matching block at the same center.
Shorten the longer block alone, or shorten both blocks. In the
latter case $X_j(x)$ and $Y_{j-1}(x)$ decrease together.
For $j=4$, shortening the block of length three removes any defect
at its center. Both smaller pairs therefore satisfy the test.
Induction gives a period for each. Applying \eqref{eq:lift} to
the first pair and Lemma~\ref{lem:closed} to the second supplies
the two periods in \eqref{eq:both}.

If $j=3>j'$ and $Y_2(x)\geqslant X_3(x)>0$ for some $x$, choose
a matching pair at $x$. Shortening the longer block decreases
$X_3(x)-Y_2(x)$, and shortening both leaves this nonpositive
difference unchanged. The preceding argument again applies.
Hence every remaining length-three block in $X$ is at a center
of defect one. In the remaining case $j=2>j'$ we exchange the
roles of the sides so that $X$ consists of singletons and $Y$
has largest length two. In either case $Y$ now has lengths at
most two.

\smallskip
\noindent\emph{Removing the blocks of bad parity.}
Any bad-parity pair of length two has two matching singletons on
the opposite side by \eqref{eq:capacity}. Indeed, all remaining
length-three blocks have good parity, and the defects require
only good-parity singletons. Removing the pair and its two
partners preserves the inequality, since the supply and demand
at the affected centers decrease by the same amounts. Use
induction and Lemma~\ref{lem:badrestore}. Once the only blocks
of bad parity are singletons, we can delete a pair of them
without affecting any required match. This decreases the third
induction variable and leaves the first two unchanged. Restore
the pair by \eqref{eq:lift} and Lemma~\ref{lem:bad}.

\smallskip
\noindent\emph{A block of length two with no partner of length three.}
We may now assume good parity. Suppose $Y$ has $n>0$ copies
of $[v,2]$ and $X_3(v)=0$. Then $X$ has $f=X_1(v)\geqslant n$
singletons at $v$. If $X$ has any length-two block, shorten it
alone or shorten one $[v,2]$ alone. Each operation preserves
the test. The chosen character on the first side commutes past
all characters of exponent one by \eqref{eq:commute}. Induction
and the two separate lifts give \eqref{eq:both}.

It remains to treat the case in which $X$ has no length-two
block. If $f>n$, remove one $[v,2]$ from $Y$ and two copies of
$[v,1]$ from $X$. The test still holds since $f-2\geqslant n-1$.
By induction the smaller pair has a period. In the original pair,
make the space for $Y$ one dimension larger. Restoring the two
singletons adds a hyperbolic plane on the $X$ side. We may thus
apply Lemma~\ref{lem:closed} with $s=1/2$ and $\tau=\chi_{-v}$.
It pairs the specified quotient on the $Y$ side with the induction
by $\chi_v$ of the smaller quotient on the $X$ side. As $X_3(v)=0$,
Lemma~\ref{lem:zero} puts every summand of this induction in the
required packet. At least one summand carries the period.

If $f=n$, remove only one $[v,2]$. Write $\sigma^-$ for the
resulting specified quotient on the second side. Induction
and \eqref{eq:lift} give
\[
               m(\pi,\chi_{-v}\nu^{1/2}\rtimes\sigma^-)>0 .
\]
If this period were nonzero on the kernel of the map onto
$\sigma$, a simple constituent of the kernel would admit a period
with $\pi$. By Proposition~\ref{prop:add} this constituent has
only adjacent pairs and fixed entries. Both endpoints of the added
pair have fixed entries, and their labels have product $(-1)^{n-1}$
because there were $n-1$ pairs at this position before induction.
Pulling a period back to the standard modules and applying
\eqref{eq:standard} would distinguish the two cores. Thus the
same labels would have product $(-1)^f=(-1)^n$ by
\eqref{eq:adjacent}. Thus the period vanishes on the kernel
and descends to $\sigma$.

\smallskip
\noindent\emph{Reduction of the defect.}
If no case above applies, $X$ has largest length three, every
such block is at a center of defect one, and every length-two
block of $Y$ is at one of these centers. The pair
$\widetilde X',Y$ in Proposition~\ref{prop:end} has one fewer
defect, regardless of the number of auxiliary blocks. Induction
gives its period, and the proposition gives the period for $X,Y$.
This completes the induction. For ordinary relevance the first
induction variable is zero throughout, so this last step is never
needed. Together with Section~\ref{sec:necessity} and
Proposition~\ref{prop:unique}, this proves Theorem~\ref{thm:main}.
\hfill$\square$

\subsection{Periods on the images of intertwining operators}
Let $M,N$ be the standard modules of the specified pair.
Write $L_M$ for the long standard intertwining operator on $M$,
normalized on a lowest $K$-type. Its image realizes the Langlands
quotient. For the deformation obtained by scaling the continuous
parameter, the kernel of $L_M$ is the first Jantzen submodule $M^1$
\cite[Propositions~14.2 and 14.5(2)]{AVTV}. Define $L_N$ and
$N^1$ in the same way. Under $\mathcal C(X,Y)$, the theorem
and \eqref{eq:standard} show that every standard period vanishes
on $M^1\times N$ and on $M\times N^1$.

Suppose $L_M=A_s\cdots A_1$ up to a nonzero scalar, with each
factor defined at the given parameter. Put $I_0=M$ and
$I_j=\operatorname{im}(A_j\cdots A_1)$. These images are closed
because the maps are morphisms in the Casselman--Wallach category.
The remaining factors map $I_j$ onto the Langlands quotient.
Define $I'_k$ similarly for a factorization of $L_N$. Pulling
the period on the quotients back to $I_j,I'_k$ gives a nonzero
period on each pair of images. Further pullback embeds the space of periods on $I_j,I'_k$
in the one-dimensional space on $M,N$. Thus pullback identifies the
period lines at successive steps. A meromorphic factorization
with poles at the given parameter requires a separate
specialization argument.

\begingroup
\raggedright
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\endgroup
\end{document}